\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,longtable,graphicx,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Graceful labelings of spiders with at most seventeen nonunit legs},
 pdfauthor={Bogdan Dumitru and Mihai Nacu},
 pdfsubject={Graceful labelings of spiders},
 pdfkeywords={graceful labeling, spider, alpha-labeling, graceful tree conjecture, computer-assisted proof}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{itemsep=2pt,topsep=5pt,parsep=0pt}
\allowdisplaybreaks[2]
\title{Graceful labelings of spiders with at most \\seventeen nonunit legs}
\author{Bogdan Dumitru\and Mihai Nacu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that a spider is graceful if at most seventeen of its legs
have length greater than one. The lengths of these legs are arbitrary,
and we may add any number of legs of length one. We divide the legs
into two groups. For the first group we prove that the hub can be
labeled zero if at most eleven legs have length greater than one.
For the second we prove that any six legs of lengths at least two
admit an $\alpha$-labeling with zero at the hub if the longest leg
has length at least 59. We also prescribe the position of its end
relative to the cut. These two results settle the case of seventeen
nonunit legs as soon as one of them has length at least 59. We give
a separate argument for lengths at most 58. The proof is
computer-assisted. For unbounded lengths we verify families of
labelings and coverings by linear inequalities over the integers.
\end{abstract}

\section{Introduction}

A graceful labeling of a tree with $m$ edges is a bijection from its
vertices to $\{0,\ldots,m\}$ for which the absolute differences on the
edges are $1,\ldots,m$ in some order. The graceful tree conjecture of
Ringel and Kotzig asserts that every tree has such a labeling
\cite{Rosa}.

For positive integers $\ell_1,\ldots,\ell_d$ let
$S(\ell_1,\ldots,\ell_d)$ be the tree obtained from paths of these
lengths by identifying one end of each. We call this tree a
\emph{spider}, the common vertex its \emph{hub} and the paths its
\emph{legs}. Lengths are measured in edges. A leg of length one is
a \emph{unit leg}.

Panpa and Poomsa-ard \cite{Panpa} treated spiders with at most four
nonunit legs. Counting all legs, Panpa, Imnang and Wasuanankul
\cite{Panpa5} proved the result for at most five legs.
Rhys \cite{Rhys6,Rhys7} and Sato \cite{Sato7} treated six and seven
legs, and Sato \cite{Sato} treated eight, nine and ten.
In \cite{DN11,DN13} we obtained bounds of eleven and then thirteen
on the number of nonunit legs. We raise the latter bound to seventeen.

\begin{mainthm}\label{thm:ordinary}
Every spider with at most seventeen nonunit legs is graceful.
\end{mainthm}

\paragraph{The choice of the legs.}
As in \cite{DN13}, we shall divide the legs into two groups.
For a list $L$ of lengths write $|L|$ for their sum. We call $L$
\emph{hub-zero} if $S(L)$ has a graceful labeling with zero at the
hub. We sometimes abbreviate this property to H0. Following
Sato~\cite{Sato}, we call $L$ \emph{supplied} if it has such a
labeling in which every edge crosses the same cut. That is, for some
integer $K$ each edge has one label at most $K$ and the other greater
than $K$. This is an $\alpha$-labeling with zero at the hub. Put $F(x)=\lfloor x/2\rfloor$. For a nonempty list the cut
is necessarily
\[
 K=K(L)=\sum_{\ell\in L}F(\ell).
\]
Indeed the vertices at even
distance from the hub are precisely the $K+1$ vertices on the lower
side of the cut. The empty list consists of the hub alone and is
supplied with cut zero. Repeated entries of a list always represent distinct
legs.

\begin{mainthm}\label{thm:hub}
Every spider with at most eleven nonunit legs has a graceful labeling
with zero at the hub.
\end{mainthm}

\begin{mainthm}\label{thm:supply}
Let $2\le a\le b\le c\le d\le e\le n$. If $n\ge59$, the list
$L=(a,b,c,d,e,n)$ is supplied. The end of the leg of length $n$ may
be given label $K(L)-15$ for even $n$ and $K(L)+16$ for odd $n$.
\end{mainthm}

If several legs have maximum length, we may specify which one is to
have the indicated end label. We do not know whether the bound 59
can be lowered.

Suppose that a spider has seventeen nonunit legs and its longest
leg has length at least 59. Choose that leg and any five others
among the nonunit legs. Theorem~\ref{thm:supply} supplies the six,
and Theorem~\ref{thm:hub} applies to the remaining eleven together
with all unit legs. The two labelings give a graceful labeling by
Lemma~\ref{lem:glue}. The hub receives the cut of the supplied six
as its label, which is at least 34.

Suppose next that the longest leg has length between 21 and 58.
We can supply that leg and any four others of length at least two
by \cite[Theorem~B]{DN13}. This leaves twelve nonunit legs, one too
many for Theorem~\ref{thm:hub}. It is therefore useful to know when
we can choose a hub-zero twelve. For instance, we show that twelve
lengths of minimum $a\ge8$ and maximum $b$ with $2b\le a+58$ suffice.
For shorter lengths we use explicit labelings on sublists.

\paragraph{Zero at a prescribed vertex.}
Theorem~\ref{thm:hub} is a case of Patterson's Spider Zero-Branch
Conjecture \cite[Conjecture~5.2.1]{Patterson}. Iansen
\cite[Corollary~4.2]{Iansen} gives, among other results, the sufficient
condition $16\min L-|L|\ge261$ for eleven legs. A finite computation
reported in \cite{Genesis} concerns ten through fourteen legs with
all lengths in $[2,12]$. Our proof does not use either result.
Patterson's correspondence gives the following consequence.

\begin{corollary}\label{cor:leaf}
A prescribed leaf of a spider can be labeled zero in a graceful
labeling if removal of its leg, retaining the hub, leaves at most
eleven nonunit legs. In particular every leaf can be prescribed for
a spider with at most twelve legs. If there are twelve nonunit legs
and any number of unit legs, every nonunit tip can be prescribed.
\end{corollary}
\begin{proof}
Keep the hub marked even if the remaining tree is a path.
Start with the labeling of Theorem~\ref{thm:hub}. At a vertex labeled
zero attach a new vertex with the new maximum label and complement
all labels with respect to that maximum. The new vertex now has label
zero. Iteration constructs the prescribed leg. Conversely the neighbor
of a leaf labeled zero has the maximum label, since the maximum
difference must occur. Complementing and deleting the leaf reverses
the step. This is the bijection of \cite[Theorems~5.3.5 and 5.3.6]{Patterson}.
\end{proof}

\paragraph{Plan of the proof.}
Section~\ref{sec:basic} gives the path constructions and two ways of
using a supplied list. In Section~\ref{sec:six} we prove
Theorem~\ref{thm:supply} by extending partial arrays. We use its
prescribed end to continue a leg after inserting other paths.
Sections~\ref{sec:lower}--\ref{sec:eleven} prove Theorem~\ref{thm:hub}
in order of the number of nonunit legs. Section~\ref{sec:ordinary}
then proves Theorem~\ref{thm:ordinary}. We describe the computational
material in Section~\ref{sec:computation}.
\section{Labelings and paths}\label{sec:basic}

We use $[a,b]$ for an interval of integers. In writing down a labeling
we usually omit the common zero and give the labels of each leg in
order starting next to the hub. A difference is also called a gap.
The following results will be used in the proof.

\begin{proposition}\label{prop:known}
A single leg is supplied. The following lists of lengths at least
two are also supplied.
\begin{enumerate}[label=\textup{(\roman*)}]
\item two lengths other than the pair $(2,2)$,
\item three lengths of maximum at least 7,
\item four lengths of maximum at least 13,
\item five lengths of maximum at least 21.
\end{enumerate}
A list of eight or nine nonunit lengths is hub-zero if its maximum
is at most twice its minimum.
\end{proposition}
\begin{proof}
For one leg of length $n$ use $0,n,1,n-1,\ldots$.
Parts (i)--(iii) are from \cite[Theorems~3.1--3.3]{Sato}.
For (iv) and the last assertion see \cite[Theorem~B and
Proposition~7.3(1)]{DN13}.
\end{proof}

\subsection{Two uses of a cut}

For a nonnegative integer $s$, a labeling of a list $B$ of sum $m$
with \emph{offset} $s$ is a labeling
with hub zero, other labels $s+1,\ldots,s+m$, and differences
$1,\ldots,m$. In particular offset zero is the hub-zero problem.
We allow the empty list. For the use of offsets on spiders see
\cite{DNalt,Rhys6,Sato}.

\begin{lemma}[Gluing]\label{lem:glue}
Let $A$ be supplied with cut $K$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $B$ admits offset $K$, then $(A,B)$ is hub-zero.
\item If $B$ is hub-zero, then $S(A,B)$ is graceful.
\end{enumerate}
In both cases any number of unit legs may be added.
\end{lemma}
\begin{proof}
In (i) increase the labels above $K$ by $|B|$. Every old difference
increases by $|B|$, leaving exactly the labels and differences for
the offset solution. For (ii) put $n=|A|+|B|$ and increase the labels
of $B$ by $K$. Replace a label $y$ of $A$ by
\[
  \begin{cases}
  K-y,& y\le K,\\
  K+n+1-y,&y>K.
  \end{cases}
\]
The two hubs now have label $K$ and this is the only overlap.
Each old difference $g$ on $A$ becomes $n+1-g$. The required
differences therefore occur once each. For (i) add units at the
end, using successive new maxima. For (ii) add them to $B$ in this
way before gluing. See also \cite[Section~2]{Sato} and
\cite[Lemma~2.1]{DN13}.
\end{proof}

Thus a supplied list may be used on either side of the argument.
In proving Theorem~\ref{thm:hub} the new paths must fit a specified
interval of labels. In proving Theorem~\ref{thm:ordinary} we are free
to change the hub label.

\begin{lemma}[Doubling]\label{lem:double}
Suppose $\ell_i\ge2$ and at most one $\ell_i$ is odd.
If the list of the $F(\ell_i)$ is hub-zero, then so is the original
list.
\end{lemma}
\begin{proof}
We use the doubling construction of \cite[Section~2]{Sato}. Let $m=\sum_i F(\ell_i)$. Replace each nonzero label $y$ at odd
depth by the pair $(2y,2m+1-2y)$, and reverse this pair at even
depth. On the leg to be made odd, if any, interchange the two
orders and put the new label $2m+1$ between its first pair and the
hub. The pairs partition $[1,2m]$. The gaps between consecutive
pairs are twice the old differences, as are the gaps into the first
pairs, measured from $2m+1$ on the changed leg. Within the pairs
the differences $|4y-2m-1|$ are distinct odd numbers, since
$4(y+y')=4m+2$ is impossible. These give all the odd differences
up to $2m-1$. The extra initial edge, if present, has difference
$2m+1$.
\end{proof}

\subsection{Alternating ends of an interval}

The following form of the path construction is convenient when a
leg has to be continued later. We give the recurrences since we
shall need the ranks of both ends of the path. See
\cite{Cattell} and \cite[Lemmas~2 and 3]{Nai}.

\begin{lemma}\label{lem:strip}
Let $[L,H]$ have size $S$, and let $1\le w\le S$. Choose one end
and a distance $p$ from it with
\begin{equation}\label{eq:legal}
  0\le 2p<w,\qquad p=0\ \text{or}\ w\ne4p+1 .
\end{equation}
There is a path on $w$ labels beginning there, alternating between the outer
$\lceil w/2\rceil$ labels at the chosen end and the outer
$\lfloor w/2\rfloor$ labels at the opposite end. Its internal differences
are $S-w+1,\ldots,S-1$. Its last label is at distance
$F(w-1)-p$ from the starting end for odd $w$, and from the opposite
end for even $w$. When $w=S$, if neither alternation nor a last label is
required, every first label in the interval is possible.
\end{lemma}
\begin{proof}
Write $b=F(w-1)$. We require a word $r_0,\ldots,r_{w-1}$ of ranks,
starting at $p$. In each parity class of positions use the integers
from zero to one less than the size of that class, once each.
Require the adjacent sums to be $0,\ldots,w-2$. Then $r_0+r_{w-1}=b$
by summing, also for the one-letter word. Read the ranks as distances
alternately from the two ends of the interval. Each internal
difference is $S-1$ minus the corresponding sum.

For $p=0$ put $r_j=F(j)$. For $2p>b$ reverse the word starting at
$b-p$. Reversal interchanges the parity classes only when they have
the same size. Alternatively, replace
each rank $x$ in a class of size $c$ by $c-1-x$.
This changes every sum $s$ to $w-2-s$ and gives the same end ranks.
For $2p=b>0$ the allowed case is $w=4p+2$.
Use the pairs
\[
  \big((p+i)\bmod(2p+1),\ (p+i+1)\bmod(2p+1)\big),
       \qquad 0\le i\le2p,
\]
in order. The sums are $2p+1,\ldots,4p$, then $2p$, then
$0,\ldots,2p-1$.

It remains to treat $0<2p<b$. Take $u=2p+2$, changing it to
$2p+4$ when $w=6p+3$. Both $u$ and $w-u$ are greater than $2p$
and different from $4p+1$. Concatenate words for these two lengths,
each starting at $p$, adding $u/2$ to the ranks of the second.
The joining sum is $u-1$ and the later sums increase by $u$.
This proves the assertion by induction on the width, doing the
smaller starting rank first at a fixed width.

For the last assertion translate to $[0,w-1]$ and reflect if necessary
so that $2p<w$. The remaining case is $w=4p+1$, $p>0$.
Start at $p$ and take successive signed steps
$+(2p+1),-(2p+2),\ldots,-4p$. This uses $[0,p]$ and $[3p+1,4p]$
and ends at zero. Append a graceful permutation of $[p+1,3p]$
starting at $2p$, available by induction. The joining gap is $2p$.
\end{proof}

We call the alternating path in Lemma~\ref{lem:strip} a \emph{strip}.
The unrestricted last path will be called an ordinary path. The
first edge into a strip has still to be accounted for. The following
observation allows us to choose the order of the strips independently
of the order in which the legs are traversed. It generalizes the
allocation of whole paths in \cite[Section~2]{Sato}.

\begin{lemma}\label{lem:pieces}
Suppose an interval of $m$ labels is left free, and the missing
differences are $1,\ldots,m$. Split the paths still to be placed
into pieces of positive widths $w_1,\ldots,w_t$ in some allocation
order, with sum $m$. Let
\[
    D_i=w_i+\cdots+w_t\qquad (1\le i\le t).
\]
In this order allocate a strip of width $w_i$ on the remaining
interval, choosing its starting side. The last piece may use an
ordinary path if it has no successor. It suffices to assign the
$D_i$ bijectively to the incoming edges of the pieces so that, from
the source label of each piece, addition or subtraction of its
assigned difference gives an allowed first label.
\end{lemma}
\begin{proof}
At allocation $i$ the interval has size $D_i$. Its two used ends
leave a single interval of size $D_{i+1}$, putting $D_{t+1}=0$.
The internal differences are $D_{i+1}+1,\ldots,D_i-1$.
Their complement in $[1,m]$ consists precisely of the $D_i$.
The intervals and side choices are known before we compute the
first labels. Now process each leg in path order, using the exit
given by Lemma~\ref{lem:strip} as the next source. The assigned
differences complete the required set.
\end{proof}

A source can be the hub, a previous piece's exit or the end of a
leg in a supplied labeling after its high labels have been raised.
We may also give some new legs their first edge at the outset,
using successive new maxima. We call such an edge a \emph{stub}.
A stub at a hub labeled zero preserves supply with the same cut.
Its end, shifted if necessary, becomes the source of the remaining
part of its leg. A terminated unit leg needs no further piece.

\begin{example}
The paths $(5,1)$ and $(3,2,4)$ supply $(2,3)$ at cut 2.
Raise their high labels by 6. The unused labels form $[3,8]$.
From zero take the incoming difference 6 and enter at rank 2
from the high end. The resulting three legs are
\[
       (11,1),\qquad (9,2,10),\qquad (6,5,7,4,8,3).
\]
The last leg uses differences $6,1,2,3,4,5$ in that order.
\end{example}
\section{Six supplied legs}\label{sec:six}

In proving the five-leg theorem in \cite[Section~5]{DN13} we used
Sato's grid construction \cite[Section~5]{Sato} to extend paths in
pairs, leaving a single path to be extended at the end. For
Theorem~\ref{thm:supply} we sometimes start with as many as five
legs already completed. This allows us to treat small differences
between consecutive lengths, including equality.

\subsection{The end of the last leg}

In a supplied labeling with cut $K$, the \emph{rank} of a label $y$
at the cut is $K-y$ for $y\le K$ and $y-K-1$ otherwise.

\begin{lemma}\label{lem:rank}\label{low:rankextension}
Suppose the tip of a leg has rank $r$ at the cut. The leg can be
extended by $t$ edges, preserving supply and the rank of the tip, if
$t=0$, or if $t\ge 2r+1$ and either $r=0$ or $t\ne4r+1$.
\end{lemma}
\begin{proof}
Suppose $t>0$. Increase all high labels by $t$. From an old low tip
$K-r$ enter the interval $[K+1,K+t]$ at $K+t-r$. From an old high
tip, now at $K+t+1+r$, enter it at $K+1+r$. Either way the new
edge has difference $t$. Complete the interval by
Lemma~\ref{lem:strip}, starting on the indicated side. The two
blocks of the interval lie on their respective sides of the new cut.
The side on which the path finishes has $F(t-1)+1$ new labels.
Its last rank measured from the outside of the interval is
$F(t-1)-r$, hence its rank at the new cut is $r$.
\end{proof}

\subsection{Partial arrays}

Use rows $0,\ldots,U$ and columns $0,\ldots,V$ as two disjoint sets
of vertices. The cell $(i,j)$ represents an edge. In a completed
array we label row $i$ by $i$ and column $j$ by $M-j$, where
$M=U+V+1$. The difference of the edge is then $M-(i+j)$.
Thus it suffices to obtain the required spider with row zero as hub
and exactly one occupied cell of each sum from 0 to $U+V$.

At level $q$, $0\le q\le5$, impose the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are $5-q$ finished legs and $q+1$ unfinished paths of
positive length from the hub. There are also $q$ paths starting at
leaves, possibly of length zero, disjoint from the hub component.
The paths cover the vertices and intersect only at the common
start of the hub paths.
\item The available end of each unfinished path and each path from
a leaf is marked. There are $2q+1$ distinct marks. Their ordered
sides and distances from the respective row or column maximum
form the \emph{profile}, recorded up to a simultaneous interchange
of the sides. The hub is never marked.
\item The occupied sums are $0,\ldots,U+V-q$, once each.
\end{enumerate}
At level zero we regard the remaining hub path as the last leg.
We require its mark to be at distance 15 from its side maximum.
In the labeling above this is precisely rank 15 at the cut $U$.

To extend the array, orient the profile as specified by the move.
Measure coordinates relative to the old maxima, subtracting
the corresponding maximum on each side. Add $u$ rows and $v$ columns,
$0\le v\le u\le v+1$. Here we use the names row and column in the
chosen orientation. If the sides are interchanged we are adding
$u$ columns and $v$ rows to the original array. Its row zero
remains the hub.
For a move to level $q'$ the new cells have consecutive relative sums
\[
                 1-q,\ldots,u+v-q'.
\]
After translation these continue the old sums without a gap.
When $u=v+1$, interchange the sides in reading the next profile.
Only the marked vertices and the new vertices may be used. To each
incoming and outgoing mark attach a temporary half-edge. We check that
every vertex of the resulting graph has degree two. Starting from the
incoming half-edges we must trace disjoint paths exhausting the graph
and reaching every outgoing half-edge. This excludes a separate cycle.
A path between marks at the same vertex can have length zero.
The test is independent of the two old maxima.

We use the following moves.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A transition has $q'=q-1$. Exactly two incoming marks are
joined, since there are two fewer outgoing marks and all are reached.
One of the two paths must come from the hub, the other from a leaf.
The join finishes a leg. Each other incoming path extends to an
outgoing mark.
\item A repetition has $q'=q$. Each path reaches its own mark in
the same profile and gains the same positive length $h$. We may
therefore apply the move any number of times before a transition.
\end{enumerate}
In particular the test preserves the path decomposition, including
the origin of each open path. It checks every intersection that
could be introduced, since the rest of the old array is untouched.

\subsection{The six lengths}

To obtain a family of six lengths, we start with an array at level
$q$ and choose $q$ successive transitions. We first specify one
list of six lengths, called the seed. Its first $5-q$ entries are
the lengths of the finished legs, in nondecreasing order. The next
$q$ entries are the lengths obtained at the successive joins.
If two paths of lengths $x,y$ are to be joined by $z$ new edges
to give length $\ell$, we require that
\[
                    \frac{\ell-x-y-z}{2h}
\]
be a nonnegative integer. We make this many repetitions before the
join, increasing the length of every open path by $h$ at each
repetition. At the transition we add to the length of each surviving
path the length of its extension. The last path must have exactly
the sixth seed length, which at this stage may be one.

At each level used, $h$ divides the entry in the second column of
the following table. Extra repetitions giving that increment on
each open path produce the change in the third column.
\[
\begin{array}{ccc}
\toprule
q & \text{increment per path}&\text{change in }(a,b,c,d,e,n)\\
\midrule
5&1&(2,2,2,2,2,1)\\
4&2&(0,4,4,4,4,2)\\
3&2&(0,0,4,4,4,2)\\
2&4&(0,0,0,8,8,4)\\
1&6&(0,0,0,0,12,6)\\
\bottomrule
\end{array}
\]
Indeed each subsequent join uses two extended paths and the last
leg uses one. The later moves are unchanged. Any nonnegative
multiples of the available rows may be added independently.

\begin{proposition}\label{prop:strong}
For $2\le a\le b\le c\le d\le e\le n$ put $D=n-F(e)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $D\ge30$ and either $d\ge4$ or $e\ge6$, the conclusion
of Theorem~\ref{thm:supply}, including the rank of the tip, holds.
\item If $d\le3$ and $21\le e\le n\le58$, the six lengths are supplied.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \textup{(i)} and Theorem~\ref{thm:supply}]
Consider the five gaps and their periods
\[
     g=(a-2,b-a,c-b,d-c,e-d),\qquad P=(2,4,4,8,12).
\]
Each row of the table increases just one gap by its period and
preserves $D$. A seed at level $q$ allows the last $q$ periods.
Index the gaps from 0 to 4. Write $g_j=r_j+P_j z_j$ with
$0\le r_j<P_j$, $z_j\ge0$. Fix the residues, and let $i$ be the
first index with $z_i>0$, taking $i=5$ if there is none.

Use seeds with gaps $r$, or, if $i<5$, with gaps $r$ increased by
one period at $i$. In both cases require $5-q\le i$. Repetitions
now attain the first five lengths, keeping the seed value
$s=n_{\rm seed}-F(e_{\rm seed})$. All that remains is to extend the
last leg by $D-s$. By Lemma~\ref{lem:rank} this works if
\begin{equation}\label{eq:sixfinish}
                D=s\quad\text{or}\quad (D-s\ge31\ 
                   \text{and}\ D-s\ne61).
\end{equation}
If $i<5$, a positive quotient among the first four gaps forces
$d\ge4$, and a positive last quotient forces $e\ge14$.
For each of the $3\,072$ residue vectors and each $i$, form the set
of available $s$. For $i=5$ there are sixteen exceptional prefixes
with $d\le3$ and $e\le5$. On these use the lower bound $59-F(e)$
for $D$. On every other region use 30. This suffices also for
Theorem~\ref{thm:supply}, since $n\ge59$ implies $D\ge\lceil n/2\rceil$.
We check that the set of available $s$ is nonempty and that for
each $D$ from the lower bound through $\min s+61$ some $s$
satisfies \eqref{eq:sixfinish}. Beyond this interval the smallest
$s$ always works.

For each initial array we are given its dimensions, orientation and
profile, and the row coordinates in order of increasing sum.
We recover the column coordinates by subtraction and trace the paths
from the hub and the remaining leaves. For each move we likewise
have one row coordinate for each relative sum. In this way we check
331 initial arrays, 302 repeatable profiles, $7\,536$ transitions
and $55\,269$ families. The preceding test succeeds in all
$18\,432$ regions. As an independent check we construct the graph
of each seed twice, first with the prescribed repetitions and then
with one extra increment at every available level.

The completed array has cut $K$ by the count of even-depth vertices.
The final tip is low for even $n$ and high for odd $n$, giving the
two stated labels.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:strong}\textup{(ii)}]
There are five choices of the first four lengths and
$\binom{39}{2}$ choices of the last two. For each of the $3\,705$
lists we have an explicit labeling, given by the positive labels
in order along each leg. With zero at the hub we check the two
permutations of labels and differences and verify that each of the
$329\,745$ edges crosses the cut of its labeling.
\end{proof}
\section{Hub-zero labelings through nine nonunit legs}\label{sec:lower}

For seven legs we can often supply five and add the other two by
Lemma~\ref{lem:glue}. To do so we need an offset on two legs which
may exceed the length of the shorter leg. For eight and nine legs
we shall usually add three legs to a supplied list. Throughout this
section we omit the unit legs, which we can add at the end.

\subsection{Verification of the offset constructions}\label{low:arithmetic}

We describe how we check a family of offset labelings. A rule gives
a division of each leg into pieces, their order of allocation, the
starting side of each piece and a signed assignment of the successive
interval sizes to the incoming edges. We check that the pieces form
disjoint chains of the required lengths and that the order of
allocation and the assignment of sizes are permutations. We find
the intervals in order of allocation and the first and last labels
of the pieces in order along each leg.
By Lemmas~\ref{lem:strip} and~\ref{lem:pieces}, for a piece of width
\(W\) starting at rank \(p\) we need only check
\begin{equation}\label{low:rank}
 W\ge1,\qquad p\ge0,\qquad W-1-2p\ge0,\qquad
 W=1\ \text{or}\ 4p+1-W\ne0 .
\end{equation}
For an ordinary path on the last interval, with no successor on its
leg, we replace the conditions on the rank by the requirement that
the first label lie in the interval.
For an explicit labeling we check the lengths, the two permutations
of labels and differences, and every required crossing of a cut.

\paragraph{One parameter.}
Suppose that the offset, the initial source labels and the widths
are affine functions of one parameter and that the widths have
fixed parities. The ends of the intervals, the starting labels,
the ranks and the required differences are then affine as well.
On an arithmetic progression indexed by \(j\ge0\), we check an
inequality \(G(j)\ge0\) by checking that \(G(0)\) and the slope of
\(G\) are nonnegative. On a finite progression we check both ends.
For an odd width we solve \(4p+1-W=0\) and check \(W=1\) at its
possible integral root in the range. If the equation holds identically,
we require \(W=1\) throughout.
Length identities are checked coefficientwise.

\paragraph{Several parameters.}
Fix the parities of the lengths and take their floor halves and
the offset as variables. Two successive divisions of pieces
may use auxiliary integers
\[
 R=\lfloor A/d\rfloor,\qquad T=\lfloor(B+cR)/e\rfloor ,
\]
where \(A,B\) are integral affine forms and \(d,e>0\). Treating
\(R,T\) as independent, the widths again have fixed parities.
For a test on the sign or nonvanishing of \(L+aR+bT\), it suffices to
apply the same test to
\[
 deL+(ae+bc)(A-i)+db(B-j)
 \quad(0\le i<d,\ 0\le j<e).
\]
Indeed, one pair gives the actual remainders. We may also strengthen
\eqref{low:rank} by dropping the allowance for \(W=1\) in the last
condition. Thus a system of affine conditions suffices for a rule
to apply.

\paragraph{Checking a covering.}
To show that the rules cover a region, take one rule and consider
its conditions in turn. At each step we must cover by other rules
the part on which the condition fails. On integers the negation
of \(G\ge0\) is \(-G-1\ge0\), and that of \(G\ne0\) is \(G=0\).
If we retain the exception for \(W=1\) in \eqref{low:rank}, the
last condition fails for \(W>1\) and \(4p+1-W=0\).
After a weak inequality we continue on the part where it holds.
After a nonvanishing condition we may check the remaining conditions
on the entire current region, since this only enlarges the set to
be covered. The covering follows by induction on the resulting
tree, provided that every branch dismissed as empty contains no
integer point.

We give the two methods used to check these implications and
emptiness claims. In either, dividing a weak inequality by the
positive gcd of its variable coefficients and rounding the resulting
constant down preserves its integer solutions. An equality is
impossible if this gcd does not divide its constant.
\begin{enumerate}
\item Eliminate a variable by pairing each lower bound with each upper
bound and cancelling the variable. All resulting inequalities are
necessary. Retain the strongest of parallel bounds and repeat, with
integer rounding as above. A contradiction proves emptiness. One may
also split at two consecutive integers or take all residue classes
modulo a specified integer and treat the parts separately.
\item Homogenize the inequalities in the nonnegative variables with
one more nonnegative coordinate \(t\), and take the slice \(t=1\).
Begin with the coordinate rays. At each cut retain the rays of
nonnegative value and, for adjacent rays \(v,w\) of values \(a,-b\)
with \(a,b>0\), add the ray through \(bv+aw\). To see sufficiency,
intersect the cone with the hyperplane of coordinate sum one.
New vertices can arise only on old edges, since in the relative
interior of a face of dimension at least two there remains a direction
parallel to the cutting plane. The inequalities tight at both of
two vertices define their smallest common face when taken as
equalities. Hence the two vertices form an edge precisely when no
third vertex satisfies all these equalities.

Test linear implications on all rays, including those with \(t=0\).
An integral form vanishing on the latter rays has its range on
\(t=1\) bounded by its values on the other rays normalized to \(t=1\).
If no ray has \(t>0\), the slice is empty. Otherwise round the
bounds inward and split over all possible integer values, possibly
none. Identities on a face may also give a gcd contradiction.
\end{enumerate}
In each use of these methods we check that no branch remains open.
We do not need a decision procedure for arbitrary systems of integer
inequalities.

\subsection{Two legs}\label{low:two}

\begin{lemma}\label{low:pair}
Let \(2\le f\le g\), \(g\ge21\), and \(0\le s\le f+g-2\).
There is an offset-\(s\) labeling of \((f,g)\) if
\[
 \begin{cases}
  2s\le5f &\quad (f\ge21),\\
  s\le2f+F(g) &\quad (f\le20).
 \end{cases}
\]
\end{lemma}

\begin{proof}
The upper bound \(f+g-2\) is necessary, since the two neighbors of the
hub must receive distinct labels in \([s+1,f+g]\). Suppose first
that \(f=g\) and \(s<f\). We use the equal-length construction
of \cite[Section~2]{Sato}. By Lemma~\ref{lem:strip} take a graceful
permutation \(\rho\) of \(1,\ldots,f\) starting at \(f-s\). At odd
depths \(i\) use \(s+\rho_i,s+f+\rho_i\) on the two legs and at even
depths interchange the two expressions. The first differences are
\(f,2f\), and each successive gap \(h\) of \(\rho\) gives \(f-h,f+h\).

For the remaining cases write \(f=2x+\epsilon\), \(g=2y+\delta\)
and consider the four choices of \(\epsilon,\delta\) separately.
We divide the two legs into at most four pieces. Their widths are
affine in \(x,y,s\) and one auxiliary integer \(r\), with even
variable coefficients. We may take \(r\) to be a floor as in
Section~\ref{low:arithmetic}, an exact quotient on a residue class
or an integer left free.

For a free \(r\), retain every test independent of \(r\) and write
the remaining weak inequalities as \(ar\ge L\), \(br\le H\), with
\(a,b>0\). Count the odd pieces for which \(4p+1-W\) depends on \(r\),
say \(m\). Each forbids at most one value. If only \(W-1\) in the
last condition of \eqref{low:rank} depends on \(r\), require
\(4p+1-W\ne0\). For each lower and upper pair impose
\[
 aH-bL\ \ge\ b(a-1)+abm .
\]
This ensures \(\lceil L/a\rceil+m\le H/b\). Hence the largest
rounded lower bound and its next \(m\) successors give enough
choices. If either set of bounds is empty there are infinitely many
choices before the exclusions.

Under the hypotheses of the lemma we obtain the following numbers
of records.
\begin{center}
\begin{tabular}{lr}
\toprule
Additional conditions & Records\\
\midrule
\(f\ge21,\ s<f,\ g>f\) & 63\\
\(f\ge21,\ s\ge f\) & 161\\
\(3\le f\le20,\ g\ge240\) & 90\\
\(f=2,\ g\ge240\) & 30\\
\bottomrule
\end{tabular}
\end{center}
Of the 344 records, 17 describe lines \(P+jV\) in \((x,y,s)\).
Here \(P,V\) are integral and the coordinates of \(V\) are coprime,
so an integral point on the line has integral \(j\). The lower
bound on \(x\) or \(y\) puts \(j\ge0\), as checked at \(P\) and
the preceding point. Each line is split into all residues of \(j\),
with a finite initial segment and an affine progression for each.
For the other records the congruence moduli are 1 and 3. By the first
method of Section~\ref{low:arithmetic} we check the covering in 170
initial parity and residue classes. The trees have \(7\,456\) nodes
in all.

Finally, for \(2\le f\le20,\ 21\le g\le239\) we enumerate
\(0\le s\le\min(f+g-2,2f+F(g))\). From the divisions into
pieces and the assignments of differences we reconstruct the two
paths and check both permutations for all \(364\,551\) triples
\((f,g,s)\), comprising \(60\,021\,900\) edges.
\end{proof}

\begin{example}
For \(f=2,\ g=21,\ s=14\) the free interval is \([15,37]\).
Divide the second leg into pieces of widths 16 and 5, and allocate
in order \(5,2,16\), always starting low. The successive sizes are
\(23,18,16\). The short leg starts at 18 in \([18,35]\). The long
leg starts at 23 in \([19,34]\), of rank 4, so its first piece
ends at \(34-(7-4)=31\). Its continuation starts at \(31-16=15\)
in the first interval. Thus the piece allocated first is traversed
last on its leg.
\end{example}

\subsection{Up to six legs}\label{low:six}

\begin{proposition}\label{low:throughsix}
Every spider with at most six nonunit legs admits a hub-zero labeling.
\end{proposition}

\begin{proof}
Use strong induction on total length. The assertion is immediate
for at most one nonunit leg. Write \(n\) for the number of nonunit
legs, \(2\le n\le6\), and \(f,g\) for the last two lengths in
nondecreasing order. If \(g\le20\), we check explicit paths for all
\(\sum_{n=2}^6\binom{18+n}{n}=177\,080\) lists.

Let \(g\ge21\). If the first \(n-2\) lengths are supplied, including
the empty list, their cut satisfies \(s\le4F(f)\le2f\). Apply
Lemma~\ref{low:pair} unless \(s\ge f+g-1\). This last inequality
forces \(n=6\), since \(3f/2<f+g-1\). It also forces \(f\) even
and \(g\in\{f,f+1\}\). For \(g=f+1\) the first four lengths are
all \(f\), and for \(g=f\) at most one can differ from \(f\).
Thus there is at most one odd length. Apply Lemma~\ref{lem:double}
to the smaller instance given by halving and rounding down.

If the supply criteria of Proposition~\ref{prop:known} do not apply
to the first \(n-2\) lengths, then \(n=4,5,6\) and their maximum
\(e\) is at most \(h=2,6,12\), respectively. If \(f>h\), exchange
\(e\) with \(f\) to obtain supply. Now
\[
 s\le3e/2+g/2\le e+g-2,\qquad s\le2e+F(g),
\]
since \(g-e\ge9\). Apply Lemma~\ref{low:pair} to \(e,g\).

It remains to consider the first \(n-1\) lengths when they all
belong to \([2,h]\). We try in turn to leave one, two or three
of these lengths to be added together with \(g\). To supply the
rest we use Proposition~\ref{prop:known} and explicit supplied
labelings of 926 quadruples in \([2,12]\) and 24 triples in
\([2,6]\). The latter are all triples in this interval except
\[
 222,\ 223,\ 224,\ 226,\ 233,\ 244,\ 333,\ 344,\ 444,\ 445,\ 446,
\]
where the digits denote lengths. See also \cite[Theorem~3.2]{Sato}.

With one entry \(u\) left we require \(s\le\min(u+19,2u+10)\),
which suffices for every \(g\ge21\) by Lemma~\ref{low:pair}.
With two or three entries left we require the cut followed by
these entries to belong to a set of 41 triples or 6 quadruples,
respectively. We verify the corresponding offsets below. If all
entries of the prefix are even we may again use
Lemma~\ref{lem:double}. The table counts the prefixes according
to the number of legs added, including \(g\), or the use of
doubling.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
\(n\)& Prefixes & Two legs & Three legs & Four legs & Doubling\\
\midrule
4 & 1 & 0 & 1 & 0 & 0\\
5 & 70 & 57 & 12 & 0 & 1\\
6 & \(3\,003\) & \(2\,900\) & 88 & 9 & 6\\
\bottomrule
\end{tabular}
\end{center}
For each of the 41 triples we have progressions in \(g\) with
steps dividing 30. In each residue class modulo 30 one of these
progressions covers all values from a certain point on. We check
the preceding values from 21 individually. For the six quadruples
we have 38 progressions and 105 initial values. The tests of
Section~\ref{low:arithmetic} prove the required offsets on the
entire progressions.
\end{proof}

\subsection{Extending a marked leg}\label{low:marked}

We shall often make one leg longer in two stages. Starting from a
supplied list, extend the marked leg by Lemma~\ref{lem:rank}, keeping
its tip at the same rank \(r\) from the cut.
In the second stage insert \(M\) vertices at the resulting cut \(k\).
Some form new legs and the rest continue the marked leg, starting
from the shifted tip \(k-r\) or \(k+M+1+r\). We include this source
when computing the first labels in Lemma~\ref{lem:pieces}.

We use progressions in which the first extension increases by two
and the continuation by one per step. Hence \(k\) and \(M\) increase
by one and the final length by three. We check the first extension
by Lemma~\ref{lem:rank}, including the possible forbidden value.
In the second insertion only the last allocated piece grows.
It is the final piece of the continuation and uses an ordinary path.
Before each allocation the lower and upper ends of the interval
have slopes one and two, respectively, and all assigned differences
have slope one. Following each leg in order, we check that the
first label of each piece of fixed width has the same slope as
the chosen end of its interval. Thus its rank is constant. For the
last piece we check that the distances of the first label from the
two ends of the interval are initially nonnegative and have
nonnegative slopes. This proves each progression from its indicated
start.

\subsection{Seven legs}\label{low:seven}

\begin{proposition}\label{low:throughseven}
Every spider with seven nonunit legs admits a hub-zero labeling.
\end{proposition}

\begin{proof}
Order the lengths \(2\le a\le b\le c\le d\le e\le f\le g\).
Put \(k=K(a,b)\), \(s=K(a,b,c,d,e)\).

\paragraph{Case 1. \(e\ge21\).}
Supply the first five by Proposition~\ref{prop:known}. Since
\(s\le5f/2\), Lemma~\ref{low:pair} applies unless
\begin{equation}\label{low:near}
 k+F(c)+F(d)+F(e)\ge f+g-1 .
\end{equation}
Now \(k\ge e/2-1>2\), so the first two legs are supplied.
Also \(k\le2F(c)\le c\). We seek an offset-\(k\) labeling of the
other five legs.

If \(g=c\) and \(k<c\), take a graceful permutation \(\rho\) of
\(1,\ldots,c\) starting at \(c-k\). On leg \(j\), \(0\le j\le4\),
use \(k+\rho_i+cj\) at odd depths \(i\) and \(k+\rho_i+c(4-j)\) at
even depths. Each depth uses one label per block. The first
differences are \(c,2c,\ldots,5c\), and each gap \(h\) of \(\rho\)
gives \(h,2c-h,2c+h,4c-h,4c+h\), exhausting the nonmultiples.

If \(k=c=f\), the first six lengths are equal to an even \(c=2u\)
and \eqref{low:near} gives \(c\le g\le3c/2+1<2c\). Here we label
all seven legs directly. Allocate first \(g\) and then six copies
of \(c\), with starts
\[
 g+6c,\quad c,\quad 6c,\quad 2c,\quad 5c,\quad 3c,\quad 4c .
\]
These are the successive interval sizes in some order. Start high
at rank zero, then alternately low and high and finally use an
ordinary path. With \(h=F(g)\) the low and high ranks on the
alternating copies are \(c-h-1\) and \(h-u\), both in \([0,u-1]\).
The last start is \(3u-h-1\) above the lower end of its interval,
in \([0,c-1]\). This verifies all placements.

Otherwise \(g>c\) and either \(k<c\) or \(f>c\).
Under these additional conditions, the ordering, \(e\ge21\),
\(0\le k\le2F(c)\) and \eqref{low:near}, we obtain the offset
on \(c,d,e,f,g\) by 93 rules. Each rule splits at most one leg,
retaining a piece of width
\(2\lfloor A/D\rfloor+\epsilon\), where \(A\) is affine in the
five floor halves and \(k\), and \(\epsilon\in\{0,1\}\).
We check the covering by the first method of
Section~\ref{low:arithmetic} for all 32 parity patterns. Only when
\(c,d,e,f\) are even can \(k=c=f\) occur, so only those patterns
require the separate domains \(k<c\) and \(f>c\).

\paragraph{Case 2. \(e\le20<f\).}
Supply \(a,b,c,d,f\). The cut \(s'=K(a,b,c,d,f)\) is at most
\(2e+F(f)\). Use Lemma~\ref{low:pair} on \(e,g\) unless
\(e+g-1\le s'\). Then \(\lceil f/2\rceil\le e+1\), so
\(21\le f\le42\) and \(f\le g\le s'-e+1\). We enumerate the
\(20\,348\) lists satisfying these bounds and check a full
labeling of each.

\paragraph{Case 3. \(f\le20\).}
For \(g\le20\) we use a supplied quadruple and a three-leg
offset for \(479\,181\) lists and explicit labelings for \(1\,519\),
giving all \(\binom{25}{7}=480\,700\) lists.

For \(g\ge21\) choose among the first six a quadruple with maximum
at least 13 or one of the 926 supplied quadruples above.
Minimize lexicographically the triple \((s_4,x,y)\) of the cut and
the two remaining lengths \(x\le y\). Of the \(\binom{24}{6}\)
prefixes, \(134\,460\) admit a choice, yielding \(2\,455\) triples.
For the two ranges of \(g\) together we check \(173\,632\) individual
offset constructions. For \(g\ge21\) we also use \(20\,336\)
progressions of steps 6, 10 and 30. As in Section~\ref{low:six},
we consider every residue modulo 30 and every earlier value from 21.
The only exception is \((s_4,x,y,g)=(14,2,2,21)\). It leaves just
one list, \((2,2,2,2,12,12,21)\), for which we check an explicit
labeling.

For the other 136 prefixes we start with a supplied list of four
fixed legs and a marked fifth leg. We add two legs and a
continuation as in Section~\ref{low:marked}. The 408 progressions
cover all three residues modulo three for each prefix and begin by 108.
The \(4\,440\) remaining instances from 21 up to the respective starts
are checked directly.
\end{proof}

\subsection{Three-leg offsets}\label{low:three}

Write \(Q(w)=\lfloor(w-1)/4\rfloor\). We state together the offset
results needed for eight and nine legs. In particular, when \(v\le20\)
the allowable upper bound increases with the largest length \(w\).

\begin{lemma}\label{low:triples}
Let \(2\le u\le v\le w\), and put \(x=F(u)\), \(y=F(v)\),
\(z=F(w)\), \(q=Q(w)\). There is an offset-\(s\) labeling of
\((u,v,w)\) in each of the following ranges.
\begin{center}
\begin{tabular}{cll}
\toprule
 & Lengths & Offsets\\
\midrule
B & \(u\ge21\) & \(5\le s\le5x\)\\
C & \(u\le20<v\) & \(14\le s\le4x+y\)\\
D & \(v\le20<w\) & \(14\le s\le4x+z\)\\
\midrule
\multicolumn{3}{l}{\textup{In the next five rows assume also }
\(w\ge59,\ s\ge34\).}\\
H & \(u\ge59\) & \(5x<s\le\min(6x,5x+q)\)\\
M & \(u\le58<v\) & \(s\le\min(5x+y,4x+y+q)\)\\
S & \(21\le v\le58\) & \(s\le\min(5x+z,4x+z+q)\)\\
T & \(6\le v\le20\) & \(4x+z<s\le5x+z\)\\
R & \(v\le5\) & \(4x+z<s\le5x+z\)\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
For B and C we make at most two divisions, taking first pieces of
widths \(2R+\epsilon\) and \(2T+\delta\) with the quotients of
Section~\ref{low:arithmetic} and denominators at most six.
For H, M, S and T we may first split off a piece of fixed width.
We check positivity of all widths, including those of the
remainders. Bounds involving \(q\) are written
as linear inequalities, using \(L\le q\) if and only if \(4L\le w-1\)
for integral \(L\). In H the bound \(s\ge34\) is automatic.
In T we retain \(s\le4x+z+q\), which follows from
\(x\le10<14\le q\). In R even the smallest starting offset is
\(29+5=34\). We consider all eight parity patterns for each row
of the table. For B, C, H, M, S and T we check the covering by the
second method of Section~\ref{low:arithmetic}. The numbers of rules
for B and C are \(1\,887\) and \(2\,010\), with \(17\,679\) nodes
in all. For H, M, S and T they are 856, \(1\,910\), \(4\,382\)
and 358, with \(40\,558\) nodes in all.

For R we use 156 progressions
\(w=w_0+12j,\ s=s_0+6j\), \(j\ge0\), with affine piece widths of
fixed parity. The starting pairs comprise every \(59\le w_0\le70\)
and \(4x<s_0-F(w_0)\le5x\) for each \(u\le v\le5\).
Both bounds on \(s\) increase by six per step, proving coverage.

It remains to prove D. Fix \(u,v\) and the parity \(b\) of
\(w=2z+b\), giving 380 choices. We need \(z\ge11-b\) and
\(14\le s\le z+4x\). For the unbounded ranges we split \(w\)
into three pieces. The first two widths have the form
\(2(Az+Bs+C)/d+\epsilon\), where \(d\mid6\) and
\(\epsilon\in\{0,1\}\). Check integrality of each quotient on
the chosen class of \(z,s\) modulo six. This fixes all parities.

Use the successive slopes
\[
 (\lambda_0,\ldots,\lambda_7)=(0,1/5,2/7,1/3,1/2,2/3,4/5,1).
\]
For each choice of \(u,v,b\) we have integers \(t_i\ge0\),
\(t_0\le14\), and rules on the seven sectors
\[
 \lambda_i z+t_i\le s\le\lambda_{i+1}z-t_i \qquad(0\le i<7).
\]
Check the affine inequalities at the vertex and on the two
generating directions for each of the \(380\cdot7\cdot36=95\,760\)
residue classes in these sectors. For the last condition of
\eqref{low:rank} we allow a width identically equal to one.
Otherwise we prove nonvanishing by a strict sign at the vertex
and compatible slopes, or by the gcd test on the residue class.

If a point misses all sectors, then for some internal slope
\(\lambda_i=p/r\) in lowest terms it satisfies
\[
 -rt_{i-1}<rs-pz<rt_i ,
\]
or it satisfies \(-t_6<s-z\le4x\). Indeed, \(s\ge14\ge t_0\), so
missing the first sector puts the point above its upper boundary.
Missing the next intervening band then puts it at or above the
next lower boundary, and so on. Each integer level in a band
defines a line of primitive direction \((r,p)\), taking \((1,1)\)
for the final band. Since \(0<p\le r\), all points from the first
admissible one onwards on this line remain in the domain.
Split each of \(74\,357\) lines into six progressions. Check nonnegative
slopes of the weak inequalities and list every initial violation
and every possible integral failure of the last test in
\eqref{low:rank}. After removing repetitions we construct and
check explicit paths at the \(333\,763\) remaining points.
\end{proof}

\subsection{Eight legs}\label{low:eight}

\begin{proposition}\label{low:througheight}
Every spider with eight nonunit legs admits a hub-zero labeling.
\end{proposition}

\begin{proof}
Order the lengths \(a\le b\le c\le d\le e\le f\le g\le h\).
If \(g\ge21\), supply \(a,b,c,d\) and the first entry at least 21
in \(e,f,g\), by Proposition~\ref{prop:known}. Write \(u,v,w=h\)
for the remaining lengths in order. The cut is at least 14.
According as the selected entry was \(e,f,g\), its floor half
is at most \(F(u),F(v),F(w)\), respectively. The other four
contributions are each at most \(F(u)\). Thus B, C or D of
Lemma~\ref{low:triples} applies, respectively.

For \(g\le20\) we check \(7\,240\) supplied quadruples and
enumerate all \(480\,700\) prefixes of length seven.
If the first four lengths form one of these quadruples we take it.
Otherwise we minimize lexicographically the cut followed by the
three unused lengths in order. A choice exists for
\(480\,526\) prefixes, giving \(13\,205\) different tuples. For \(h\ge21\)
there are six progressions for each tuple, one per residue modulo
six, all starting by 455. By Section~\ref{low:arithmetic} we check
that these progressions, \(400\,180\) finite progressions and
\(432\,421\) individual constructions cover every \(21\le h\le455\).

The other 174 prefixes use 93 supplied lists of five fixed legs and
a marked sixth. Insert two new legs and a continuation by
Section~\ref{low:marked}. The 522 progressions cover all residues
modulo three and start by 129. We verify the \(13\,698\) earlier
cases with \(h\ge21\) directly.

Finally, when \(h\le20\), we have \(60\,611\) offset constructions.
They give a labeling for \(1\,556\,701\) lists with the first
choice of quadruple and \(2\,389\) with an alternative choice.
Direct labelings of \(3\,185\) lists complete the
\(\binom{26}{8}=1\,562\,275\) possibilities.
\end{proof}

\subsection{Nine legs}\label{low:nine}

\begin{proposition}\label{low:throughnine}
Every spider with at most nine nonunit legs admits a hub-zero labeling.
\end{proposition}

\begin{proof}
It remains to treat nine lengths
\(2\le a\le b\le c\le d\le e\le f\le g\le h\le i\).
For \(h\ge21\) and \(i\le2a\) apply Proposition~\ref{prop:known}.
Thus in Cases 1--3 we may assume \(i\ge2a+1\), so \(F(a)\le Q(i)\).

\paragraph{Case 1. \(h\ge59\).}
By Theorem~\ref{thm:supply} supply \(a,b,c,d,e\) and the first
entry \(Y\ge59\) in \(f,g,h\). For the three remaining lengths
\(u\le v\le w=i\) use the notation of Lemma~\ref{low:triples}.
The cut satisfies
\[
 34\le s\le\min(5x,4x+q)+F(Y).
\]
If \(Y\) is the entry \(f\), then \(F(Y)\le x\), and B or H applies.
For the entry \(g\) we have \(u\le58<v\), \(F(Y)\le y\), and M
applies. For the entry \(h\) we have \(v\le58\), \(F(Y)\le z\).
Use S for \(v\ge21\) and D, T or R for \(v\le20\).

\paragraph{Case 2. \(21\le h\le58,\ i\le457\).}
Supply \(a,b,c,d\) and the first entry \(Y\ge21\) in \(e,f,g,h\).
Let \(u,v,w,x=i\) denote the remaining lengths in order, and \(j\)
the first entry at least 21 in \(u,v,w,58\). Then \(Y\le j\),
\(Y\le x\) and \(d\le u\). It follows that
\begin{equation}\label{low:four}
 14\le s\le\min\{4F(u)+F(j),\ 4F(u)+F(x),\
                  3F(u)+F(j)+Q(x)\}.
\end{equation}
For every \(2\le u\le v\le w\le58\), \(\max(21,w)\le x\le457\)
and \(s\) in \eqref{low:four}, we check an offset-\(s\) labeling
of \((u,v,w,x)\). For four to six pieces, fixing the orders,
parities and assignments of differences leaves at most two
integral half-widths to be chosen. We solve for these and check
the resulting widths and ranks. In the remaining \(1\,146\) cases
we use seven pieces, dividing the last leg into four parts.
The respective counts for four through seven pieces are
\[
 5\,286\,421,\quad 118\,079\,875,\quad
 345\,888\,938,\quad 1\,146 .
\]
In an independent enumeration of all \(469\,256\,380\) choices of
\((u,v,w,x,s)\), we construct the paths from the same divisions and
assignments and check both permutations of labels and differences.

\paragraph{Case 3. \(21\le h\le58,\ i\ge458\).}
If \(e\ge21\), supply the first five. For
\(21\le f\le g\le h\le58\), \(i\ge458\), \(14\le s\le5F(f)\),
we obtain the four-leg offset by 547 rules. We check the covering
for all 16 parity patterns by the second method of
Section~\ref{low:arithmetic}. The trees have \(2\,420\) nodes in all.

Otherwise \(a,b,c\le20\). Put \(U=K(d,e,f,g,h)\). We will
supply these five legs with an auxiliary sixth leg of length \(m\),
then extend it to \(i\). For each of the \(1\,330\) triples \(a,b,c\)
we have three constructions with parameters
\(t\in\{0,1\}\), \(D\le40\) and \(k_0\le56\), representing all
residues of \(t+D\) modulo three. Choose \(t+D\equiv i-U\pmod3\)
and put
\[
 \ell=(i-U-t-D)/3,\qquad m=2\ell+t,\qquad k=U+\ell .
\]
Since \(5\le U\le145\), we have \(\ell\ge51\), \(m\ge59>h\)
and \(k\ge56\). By Theorem~\ref{thm:supply} the auxiliary leg
has tip of rank 15 at cut \(k\). Insert \(a,b,c\) and a continuation
of length \(k+D\), giving \(m+k+D=i\). We check this insertion
for every \(k\ge k_0\) as in the second stage of
Section~\ref{low:marked}. Here and in Case 4 we test the insertion
identities and inequalities formally for \(k\ge k_0\). We apply them
only to a supplied labeling with the required cut and marked tip.
The continuation starts from \(k-15\)
or \(k+M+16\) according as \(t=0\) or 1, where \(M=a+b+c+k+D\).

\paragraph{Case 4. \(h\le20\).}
We use a similar construction. For each of the
\(\binom{23}{5}=33\,649\) choices of \(a,b,c,d,e\) we check a
supplied labeling with a marked sixth leg of length \(m_0\) and
tip rank 15. Put \(U=K(a,b,c,d,e)\). With the same notation
\(m=2\ell+t,\ k=U+\ell\), extend \(m_0\) to \(m\), requiring
\(m-m_0\) even and at least 32 or odd and at least 63. This
suffices by Lemma~\ref{lem:rank}. Over all triples \((f,g,h)\)
we use \(7\,979\) rules. Each prescribes \(t,D,k_0\) and the
insertion of these three lengths and a continuation of length
\(k+D\) for all \(k\ge k_0\). Take the least \(\ell\) satisfying
both the extension and cut requirements. Increasing \(\ell\)
by one increases the final length \(3\ell+t+U+D\) by three.
For each of the \(1\,562\,275\) prefixes we check that every residue
modulo three occurs with a starting value at most 155.

Finally we check all \(h\le i\le155\) for each prefix. Besides
using the marked leg, we may select a supplied list of four or five
of the nine entries and use its cut as the offset for the remaining
lengths. In \(1\,399\) cases we include \(i\) in the supplied list.
We check \(7\,240\) supplied quadruples and \(32\,958\) supplied
quintuples. For the offsets we check \(1\,566\,079\) families on
four legs and \(159\,030\) on five legs, each on a finite progression
of step six. With \(50\,324\) direct labelings this covers all
\(135\binom{26}{8}+\binom{27}{9}=215\,593\,950\) lists.
\end{proof}
\section{Ten nonunit legs}\label{sec:ten}

\begin{proposition}\label{ten:main}
Every list of ten nonunit lengths admits a hub-zero labeling.
\end{proposition}

Write the lengths as
\[
 2\le a\le b\le c\le d\le e\le f\le g\le h\le i\le j,
 \qquad B=F(a)+\cdots+F(f),\qquad Q(t)=\lfloor(t-1)/4\rfloor .
\]
Selections are by position. We write $[P]$ for 1 if $P$ holds and 0 otherwise.
We first treat the case of nine short legs and then several ranges
in which many of the lengths are comparable. This leaves $i\ge21$
and $j>2a$. For $21\le i\le58$ we supply five legs. For $i\ge59$
we supply six, or in two ranges seven. In the latter case only
three new paths need be fitted to the cut.

\subsection{Nine lengths at most twenty}\label{ten:short}

Assume $i\le20$. We first explain how to cover all sufficiently large $j$
in each of the three residue classes modulo three. Choose five lengths
$A$ among the first nine, write $U=K(A)$ for the sum of their floor
halves, and let $o$ count their odd entries. Write $x_1,\ldots,x_4$
for the other four lengths. For each of the $\binom{23}{5}=33\,649$
possible lists $A$ we give a supplied labeling of $A$ together with
a marked sixth leg of length $m_0$. Its tip has rank 15 from the cut.

We may increase $m_0$ to $m=2\ell+p$, $p\in\{0,1\}$, provided that
$w=m-m_0$ is zero or $w\ge31$, $w\ne61$. Apply Lemma~\ref{lem:rank} for positive $w$.
Thus the cut is $k=U+\ell$, and
the tip is $k-15$ for $p=0$, $k+16$ for $p=1$.

Start any subset of the four new legs with stubs numbered consecutively
from 1. Put $b_r=0$ on a leg without a stub and otherwise let $b_r$ be
its stub number. A rule specifies $p$, an integer $D$ and a lower
bound $k_0$ for $k$. Insert the four remaining paths and a further
$k+D$ vertices on the marked leg, so that
\[
 M=\sum_{r=1}^4\bigl(x_r-[b_r>0]\bigr)+k+D,
 \qquad j=m+k+D=3\ell+p+U+D .
\]
After insertion the sources on the four new legs are zero or
$2k+o+p+b_r+M$, and the marked source is $k-15$ or $k+M+16$.

We use $15\,833$ rules without stubs and $13\,734$ with stubs. Each
gives the pieces of Lemma~\ref{lem:pieces}. Only the last allocated piece
grows. It terminates the marked leg and its width increases by one
with $k$. Before every allocation the lower and upper ends of the
free interval have slopes one and two in $k$, and the suffix sums
have slope one. In path order check that each fixed piece has constant
admissible starting rank. This determines the slope of its exit.
For the final piece check that the distances of the starting label
from the two ends are nonnegative at $k_0$ with nonnegative slopes.
The placement inequalities thus hold for all $k\ge k_0$.
The evaluations at $k_0$ and $k_0+1$ are formal. We use a rule
only when the marked supply realizes $k,p$ and, for a rule with
stubs, the specified odd count $o$.

For each applicable rule take the least $\ell$ with $U+\ell\ge k_0$
and $w\ge32$ for even $w$, $w\ge63$ for odd $w$. Each further increment
of $\ell$ increases $j$ by three. Minimize the starting value in each
residue class. Two computations give all three classes for each
of the $\binom{27}{9}=4\,686\,825$ prefixes. The largest minimum is
193. The following table accounts for all $j\ge i$ strictly below
the corresponding minima.
\[
\begin{array}{lr}
\toprule
\text{Construction} &\text{Lists}\\
\midrule
\text{Supplied five and a five-path offset} &356\,817\,850\\
\text{Explicit labeling} &273\,827\\
\text{Marked leg, }w=0\text{ or odd }31\le w\le59 &5\,621\\
\text{Ten whole legs} &372\,445\\
\midrule
\text{Total} &357\,469\,743\\
\bottomrule
\end{array}
\]
The first line uses $32\,958$ supplied five-tuples and $5\,984\,817$
offset records, matching both the remaining lengths and the cut.
For every stored labeling check the label and difference permutations
and, where required, the cut and tip. For whole legs try the recorded
allocation orders, assigning the largest unused suffix sum to a high
start or the smallest to a low start, with an unrestricted final
start. This restricted choice suffices whenever it gives a witness.
All four tests use the actual sources of the pieces.

\subsection{Comparable lengths}\label{ten:ratio}

Suppose now that $i\ge21$. If $a\ge8$ and $2j\le a+58$, then $a\le58$.
There are
\[
 \sum_{a=8}^{58}\binom{\lfloor(a+58)/2\rfloor-a+9}{9}
 =314\,707\,536
\]
lists in this larger region, omitting the restriction on $i$.
The whole-leg test with $1\,905$ allocation orders covers
$314\,655\,055$ lists. For the remaining $52\,481$ we use a table
of $55\,228$ ways of splitting the legs into pieces. The check is
direct and uses no result on fifteen legs.

The next two regions are unbounded.
\begin{align*}
 \mathrm{I}\quad &a\ge20,\quad j\le2a,\quad 2j>a+58,\\
 \mathrm{II}\quad &g\ge20,\quad B>5F(g),\quad 2j<3g,\quad j>2a .
\end{align*}
Choose up to three lengths as a supplied list, with the empty list
representing just the hub. Proposition~\ref{prop:known} applies.
Every selected pair or triple has maximum at least 12. Indeed in region II,
$F(a)+F(b)>F(g)\ge10$, giving $F(b)\ge6$. Use some of the other legs
for stubs and allocate the rest of each leg as a single piece.
With total length $N$ and $m$ stubs, an incoming difference $d'$ gives
first label $y=d'$ from the hub or $y=N-m+s-d'$ from stub $s$.

For each parity word write the lengths as $2h_s+p_s$,
$1\le s\le10$. The order requires
$h_{s+1}-h_s\ge[p_s>p_{s+1}]$. The domain and the placement
tests are affine in the $h_s$, since each width has fixed parity.
For a nonfinal piece of width $w$ and starting rank $r$ the possible
failures to be excluded are
\[
 -1-r\ge0,\qquad 2r-w\ge0,\qquad 4r+1-w=0 .
\]
This test can discard a valid singleton. For the last piece in
$[L,H]$ the failures are $L-1-y\ge0$ and $y-H-1\ge0$.

We recover the tests from each layout and show that no integer
point is missed by every layout. At a node where we select a layout,
any such point must satisfy one of its failure conditions. For each
condition a child rules out such a point, either arithmetically
or by further layouts. Once the child for a weak inequality has been
checked, later branches may assume its integer complement.
An equality adds both signs, with no
assumption on continuation. A split of an integer variable at $b'$
uses both $\le b'$ and $\ge b'+1$. From a nonnegative integral
combination of available forms required to be nonnegative one may
derive another such form by dividing by a common positive divisor
of the variable coefficients and rounding the constant down.
A strictly negative constant ends the branch. Each combination
uses at most 32 terms, entries of magnitude at most $10^6$ and
weights below $2^{63}$, so signed 128-bit sums suffice.
The counts over all $2^{10}$ parity words in each region are
\[
\begin{array}{crrrr}
\toprule
 &\text{Layouts}&\text{Layout nodes}&\text{Rounded cuts}&
 \text{Contradictions}\\
\midrule
\mathrm I &82\,385&20\,631\,744&3\,127&436\,990\,208\\
\mathrm {II}&95\,275&17\,138\,840&3\,990&352\,178\,878\\
\bottomrule
\end{array}
\]
No coordinate splits are needed.

If $j\le2a$, then $a\ge11$. Unless covered by the finite check,
$3a\ge2j-a>58$, giving region I. Henceforth
\begin{equation}\label{ten:smallest}
 j>2a,\qquad F(a)\le Q(j),\qquad a\le7\ \text{or}\ 2j>a+58,
\end{equation}
and region II may also be excluded.

\subsection{Offset certificates}\label{ten:arithmetic}

For the three- and four-leg rules below we use the verification of
Section~\ref{low:arithmetic}. Start with one piece per leg.
A cut retains a prefix of width $2q+p$, $p\in\{0,1\}$, and appends the
remainder to the list of pieces as its child. Only tips can be cut.
Check positivity of both pieces, the allocation permutation, the
starting sides and a signed assignment of the suffix sums as in
Lemma~\ref{lem:pieces}. Up to three cuts are allowed. Two half-widths
$q$ may be the successive quotients $R,T$ of
Section~\ref{low:arithmetic}. The third can be any prescribed integral
affine form in the input floor halves, $K,R,T$. The rule specifies
which cut uses each formula. Parities are still fixed, so the
remainder tests and the coverage argument apply unchanged. A
designated singleton must have width one.

\subsection{Progressions in one long leg}\label{ten:progressions}

Here we hold $K$ and all but one length fixed. Denote the
variable length by $x$ and take $s$ further legs $T_i$ of lengths $z_i$,
$0\le i<s$, in a chosen order. Put $M=x+\sum_i z_i$. Allocate
\[
 A_0,T_0,A_1,T_1,\ldots,A_{s-1},T_{s-1},A_s ,
\]
where the $A_i$ form the leg of length $x$, in path order. Let $P_i$
count the vertices allocated before $T_i$. Hence the successive main
widths are $P_0$, the differences $P_i-P_{i-1}-z_{i-1}$, and
$M-P_{s-1}-z_{s-1}$. Start $A_0$ high with difference $M$, at rank
$\rho_0=K$. Choose bits $e_i$ and a permutation $\pi$. Of the two
unpaid differences adjacent to $T_i$, assign
\[
 M-P_i-e_i z_i \ \text{to the start of } T_{\pi(i)},\qquad
 M-P_i-(1-e_i)z_i\ \text{to the join from } A_i\text{ to } A_{i+1}.
\]
All suffix sums are used once. Start $A_{i+1}$ opposite the exit
side of $A_i$. If $T_i$ takes $t_i$ vertices from this next starting
side, the join has difference $M-P_i+\rho_i-t_i-\rho_{i+1}$,
since the preceding exit lies $1+\rho_i$ places beyond the free
interval just after $A_i$. We must therefore take
\[
 \rho_{i+1}=\rho_i+(1-e_i)z_i-t_i .
\]
Use a prescribed ordinary start on $A_s$.

The following increments keep all ranks fixed. Permutations are in
cycle notation, and $L,H$ denote the low and high sides.
\[
\begin{array}{cccccc}
\toprule
s & \pi & \text{Sides of }T_i &\Delta x &(\Delta P_i)&
 \text{Increments of main widths}\\
\midrule
3 &(0\,1\,2)   & L,H,L   &7  &(2,4,6)&(2,2,2,1)\\
4 &(0\,2\,1\,3)& L,L,H,L &17 &(6,10,12,14)&(6,4,2,2,3)\\
\bottomrule
\end{array}
\]
Indeed, all main widths before $A_s$ grow by even amounts. At $T_i$
the lower end advances by $\Delta P_i/2$ and the upper by
$\Delta x-\Delta P_i/2$. On the specified side of $T_{\pi(i)}$ this
advance equals $\Delta x-\Delta P_i$, as required by its assigned
difference. The recurrence then fixes the main ranks. Check positive
widths, the start inequalities and the assignment at the first
point. For each growing alternating piece of initial width $w$,
increment $g'$ and rank $r>0$, find the possible integral solution
$t\ge0$ of $w+g't=4r+1$. Every such point requires a separate valid
placement. All other points follow from Lemma~\ref{lem:strip}.

\subsection{The range \texorpdfstring{$21\le i\le58$}{21 to 58}}\label{ten:middle}

Supply $a,b,c,d,y$ by \cite[Theorem~B]{DN13}, where $y$ is the first
entry at least 21 in $e,f,g,h,i$. Denote the other four entries by
$u\le v\le w\le z$, and put $x=j$. Let $m$ be the first entry at
least 21 in $u,v,w,z,58$. We have $y\le\min(m,x)$ and $d\le u$.
Thus \eqref{ten:smallest} gives
\[
 14\le K\le
 \min\{4F(u)+F(m),\,4F(u)+F(x),\,3F(u)+F(m)+Q(x)\}.
\]
Enumerate all $487\,635$ ordered quadruples $2\le u\le v\le w\le z\le58$,
each with $14\le K\le4F(u)+F(m)$. There are $13\,773\,378$ such
quadruple and cut pairs. For each pair the remaining restrictions are
\[
 x\ge\max\{21,z,2(K-4F(u)),4(K-3F(u)-F(m))+1\}.
\]

Two computations check the following decomposition. For each pair
we choose a threshold $1\le H\le3000$. Starting at
$H,H+1,\ldots,H+16$, use the period 17 construction of
Section~\ref{ten:progressions}. This gives $234\,147\,426$
progressions, with $123\,966\,942$ separate placements at
$123\,639\,852$ distinct exceptional targets. The two counts differ
because several pieces can reach a forbidden rank simultaneously.

Below $H$ split the admissible $x$ into progressions of step six.
Each record covers the next positive number of terms in one progression.
Require that each progression be exhausted exactly. A record uses one
of $3\,592$ templates with five to seven pieces, a single separate
placement, or a single case for the residual check. In a template the
cut widths are $2(A+tD)+p$ with $t$ the index in the record. All
parities are fixed, so the width and rank inequalities are affine
and are checked at the two ends. Test each integral zero of $4r+1-w'$
for an alternating piece of width $w'$. A zero is permitted only at
a singleton, and a form identically zero requires a singleton throughout.
This covers $8\,798\,202\,044$ finite targets, including $738\,790$
residual cases.

For a residual case $(K,u,v,w,z,x)$ the number $O$ of odd supplied lengths
can matter. Enumerate
\[
 21\le y\le\min(m,x),\qquad 2\le a\le b\le c\le d\le\min(u,y),
\]
retaining \eqref{ten:smallest} with $j=x$ and the required sum of
the five floor halves. This includes every possible original choice.
There are $2\,835$ residual cases with no choice and $1\,901\,040$
pairs of a case and a required $O$. For each such pair we give
a separate placement. Deduct any stubs and let $M$ be the remaining
inserted mass. The source for the continuation of stub $s$ is
$2K+O+s+M$. The check expands
every placement, requiring the inserted labels and differences to
permute $[K+1,K+M]$ and $[1,M]$, respectively. It checks $415\,237\,914$
new edges. This finishes the range $i\le58$.

\subsection{A two-path extension}\label{ten:extension}

The following construction adds a whole leg while controlling the
rank of the end of another. We state it for arbitrary attachment
vertices.

\begin{lemma}\label{ten:path}
Let a tree have an $\alpha$-labeling with cut $k$, and let $t,v$
be vertices of ranks $r,s$ from the cut, possibly the same vertex.
Append a path of $u\ge1$ edges at $v$ and a path at $t$. Write
$X$ for the side opposite $t$ and $Y$ for the side of $t$.
Let $\ell$ be the number of new vertices of the first path on $X$,
namely $\lceil u/2\rceil$ if $v$ is on $Y$ and $F(u)$ otherwise.
Choose an integer $h$ satisfying \eqref{eq:legal} for width $u$,
and suppose that
\[
 c=s-h\ge2,\qquad r+c\ge\ell .
\]
For each integer $0\le d<c$ the second path may have length
\[
 P_d=4c+2r+2+2d
\]
with its new end on $Y$ of rank $R=2c+r+u-\ell$.
For every length $L\ge P_1+2R+1$ we can also attain rank $R$,
with the new end on $Y$ for even $L$ and on $X$ for odd $L$.
In all cases the resulting labeling is an $\alpha$-labeling, with
old low labels unchanged and old high labels raised by the number
of new vertices.
\end{lemma}

\begin{proof}
Put $q=2c$, $p=2(r+c+1+d)$, $M=q+u+p$. Raise old high labels by
$M$ and index the inserted labels from the two outer ends, starting
at zero. A join from an old rank $b$ to an opposite new index $i'$
has difference $M+b-i'$. Opposite new indices $i',j'$ give difference
$M-1-i'-j'$.

Let the path from $t$ traverse $A$ of width $p$ and then $B$ of
width $q$, both starting on $X$. Call the path from $v$ the piece
$C$ and start it opposite $v$. Allocate in the order $B,C,A$, with
respective starting ranks
\[
 c-1-d,\qquad h,\qquad r+c-\ell .
\]
Both even widths are admissible, since
$0\le c-1-d<q/2$ and $0\le r+c-\ell<p/2$. The side counts
define a common cut. The internal differences leave
$M,M-q,p$ unused. The starts of $C,A$ have outer indices
$c+h=s$ and $c+\ell+r+c-\ell=r+q$, giving $M,M-q$. The exit of $A$
is on $Y$ at relative rank $\ell+d$, hence at outer index $c+u+d$.
The join to $B$ gives $M-1-(c+u+d)-(c-1-d)=p$. Finally $B$ exits
on $Y$ at outer index $d$, of rank
$c+(u-\ell)+p/2-1-d=R$ from the new cut.

For a prescribed length $L\ge P_1+2R+1$ use $d=0$ or $1$.
Both values of $L-P_d$ exceed $2R$ and at most one equals $4R+1$.
Insert the remaining vertices opposite the tip at rank $R$ as in
Lemma~\ref{lem:rank}. Its proof uses only the crossing property
and the rank of the tip, so it applies to this tree as well.
\end{proof}

\subsection{Seven supplied legs and three new legs}\label{ten:seven}

\begin{lemma}\label{ten:sevensupply}
The list $(a,b,c,d,e,f,y)$ is supplied if $f\le9$ and $y\ge100$,
or if $f\le19$ and $y\ge670$.
\end{lemma}

\begin{proof}
For the first assertion we check a table of $2\,522$ explicit
supplied labelings. For each of the $1\,716$
sorted six-tuples in $[2,9]$, retain the rows with last length $y_0$
and terminal rank $r$ satisfying $y_0+2r+1\le100$.
For every six-tuple at least one row remains, and the exceptional
values $y_0+4r+1$ of its remaining rows have no common value at
least 100. Apply Lemma~\ref{lem:rank}.

For the second assertion supply $a,b,c,d,e,59$ by
Theorem~\ref{thm:supply}. The marked tip is high of rank 15 and
$34\le k\le29+5F(f)$. Apply Lemma~\ref{ten:path} with this tip as
$t$ and the hub as $v$, taking $u=f$, $h=\lfloor(f-1)/2\rfloor$,
$c_0=k-h$ in place of $c$, and $\ell=F(f)$. Here $h$ is admissible,
$c_0\ge25$ and $\ell\le9$. We need
\[
 59+P_1+2R+1=124+8c_0+2\lceil f/2\rceil\le670 .
\]
Indeed $c_0\le30+4F(f)$ for even $f$ and $c_0\le29+4F(f)$ for odd
$f$. The maximum bound is attained at $f=18$, $k=74$.
\end{proof}

For $2\le u\le v\le w$ and $K\ge55$ the following three-leg offsets
are available. Put $D=\min(6F(u),54)$.
\[
\begin{array}{cll}
\toprule
 & \text{Lengths} &\text{Further bounds on } K\\
\midrule
\mathrm B &u\le699,\ v\ge100 &K\le D+F(v)\\
\mathrm C &21\le v\le699,\ w\ge100 &K\le D+F(w)\\
\mathrm T &6\le v\le20,\ w\ge100 &5F(u)+F(w)<K\le D+F(w)\\
\mathrm R &v\le5,\ w\ge100 &5F(u)+F(w)<K\le6F(u)+F(w)\\
\bottomrule
\end{array}
\]
For the first three rows we use the method of
Section~\ref{ten:arithmetic} on $24$ parity domains, with $3\,746$
rules and $18\,939$ nodes. In the last row put $w=w_0+12t$ and
$K=K_0+6t$, with $100\le w_0\le111$, $t\ge0$. The interval for
$K_0-F(w_0)$ contains $F(u)$ integers. This gives
$12\sum_{v=2}^5\sum_{u=2}^v F(u)=156$ progressions. On each
progression the half-widths are affine in the parameter. Check the
initial values and slopes of the inequalities and test for every
integral forbidden rank as in Section~\ref{low:arithmetic}.

Now assume $i\ge59$. In the following two cases take the indicated
threshold
\[
 T=\begin{cases}
 100 & f\le9,\ i\ge100,\\
 700 & 10\le f\le19,\ i\ge700 .
 \end{cases}
\]
Supply $a,\ldots,f$ together with the first $y\ge T$ in $g,h,i$.
Write the remaining lengths as $u\le v\le w=j$. We have
$55\le K=B+F(y)\le D+F(y)$.
\begin{itemize}
\item If $y$ is at position $g$, then $u\ge100$ and
$K\le54+F(u)\le5F(u)$. Use row B of
Lemma~\ref{low:triples}.
\item If $y$ is at position $h$, then $u\le699$ and $100\le y\le v$.
Use row B.
\item If $y$ is at position $i$, then $v\le699$ and $100\le y\le w$.
Use row C when $v\ge21$. For $v\le20$ apply
Lemma~\ref{low:triples}, row D through $4F(u)+F(w)$ and rows T or R
through $5F(u)+F(w)$. For larger cuts use row T or R above.
\end{itemize}

\subsection{Six supplied legs and four new legs}\label{ten:four}

For $2\le u\le v\le w\le x$, $x\ge59$, let $m$ be the first entry
at least 59. Under the assumptions
\begin{equation}\label{ten:cuts}
 34\le K\le\min\{5F(u)+F(m),\,4F(u)+F(m)+Q(x)\}
\end{equation}
the following table gives four-leg offsets. The position column
refers to $m$.
\[
\begin{array}{ccl}
\toprule
 &\text{Position}&\text{Further assumptions}\\
\midrule
\mathrm{Aa}&1&K\le5F(u)\\
\mathrm{Ab}&1&K>5F(u),\ 2x\ge3u\\
\mathrm B&2&u\ge20\\
\mathrm{Bl}&2&10\le u\le19\\
\mathrm C&3&u\ge20\\
\mathrm{Ce}&3&10\le u\le19,\ v\text{ even}\\
\mathrm{Co}&3&10\le u\le19,\ v\text{ odd},\ w\le699,\
 K\le\min(5F(u)+349,394)\\
\mathrm D&4&u\ge10,\ x\ge210\\
\bottomrule
\end{array}
\]
We apply Section~\ref{ten:arithmetic} with $68\,301$ rules and
$1\,051\,810$ nodes. There are $112$ parity
domains, since rows Ce and Co each specify the parity of $v$.

Two further ranges for $K\ge34$ are needed.
\begin{enumerate}
\item $u\le9$, $w\le99$, $x\ge59$.
Let $m'$ be the first entry at least 59 in $v,w,99$.
Require $K\le5F(u)+\min(F(m'),F(x))$.
\item $u\ge10$, $w\le58$, $59\le x\le209$, with
$K\le\min(5F(u)+F(x),4F(u)+F(x)+Q(x))$.
\end{enumerate}
In the first range enumerate $(u,v,w,K)$ with
$34\le K\le5F(u)+F(m')$. For each of the $758\,560$ choices we
give a threshold $H$ and seven placements starting at
$H,\ldots,H+6$. Check the period seven construction of
Section~\ref{ten:progressions}. No forbidden rank occurs on any
of the $5\,309\,920$ progressions. Below $H$ start at
$\max(59,w,2(K-5F(u)))$. This leaves $406\,765\,743$ finite cases
in the first range and $275\,024\,499$ in the second. For each we
check a placement with four to seven pieces. An independent
enumeration takes these cases in order, constructs the labelings
and verifies both permutations on all $259\,929\,151\,428$ edges.

\begin{proof}[Conclusion of the proof of Proposition~\ref{ten:main}]
Assume that none of the earlier cases applies. Supply $a,\ldots,e$
and the first $y\ge59$ in $f,g,h,i$ by Theorem~\ref{thm:supply}.
Write the remaining lengths as $u\le v\le w\le x=j$. Since
$y\le m$, $e\le u$ and $F(a)\le Q(x)$, we have \eqref{ten:cuts}.

If $f\le9$, we have $i\le99$, $u=f$, $w\le99$ and $y\le\min(m',x)$.
Range 1 above applies. Otherwise $u\ge10$, and we distinguish
the four positions of $m$.
\begin{enumerate}
\item If $m$ is first, then $u=g$ and $K=B$. Use Aa when
$K\le5F(u)$. Otherwise the exclusion of region II gives $2x\ge3u$
and Ab applies.
\item If $m$ is second, use B or Bl.
\item If $m$ is third and $u\ge20$, use C. Otherwise $u=f\le19$.
The exclusion of the seven-leg case gives $w=i\le699$, so
$K\le5F(u)+349\le394$. Use Ce or Co according to the parity of $v$.
\item If $m$ is fourth, use D for $x\ge210$. For smaller $x$ we have
$w\le58$ and range 2 above applies.
\end{enumerate}
In every case raise the high labels of the supplied part and insert
the indicated offset by Lemma~\ref{lem:glue}.
\end{proof}
\section{Eleven nonunit legs}\label{sec:eleven}

We finish the proof of Theorem~\ref{thm:hub}. Delete the unit legs,
which can be restored at successive maxima. In view of
Section~\ref{sec:ten} it suffices to treat the list
\begin{equation}\label{el:list}
  2\le a\le b\le c\le d\le e\le f\le g\le h\le i\le j\le x.
\end{equation}
We use strong induction on the sum. In particular we may always
discard a case with at most one odd entry, by Lemma~\ref{lem:double}.
Indeed, on passing to the floor halves we either reduce the number
of nonunit legs or reduce the sum at degree eleven.

Our first division is according to the \emph{second} largest
length \(j\). For \(j\le58\) we will cover the possible values of
\(x\) by arithmetic progressions and finite sets. For \(j\ge59\)
we can put one of the long legs into a supplied spider. If we
put two long legs there, we reduce the number of paths to be
inserted, but the cut may become too large. For this reason we
will need insertion lemmas in which the admissible cut increases
with some of the remaining lengths.

\subsection{Verification of the placements}\label{el:checks}
We give the tests common to the constructions below. They are
independent of how the placements were found.

If a supplied list has cut \(K\) and \(O\) odd entries, its total
length is \(2K+O\). In the insertion of Lemma~\ref{lem:pieces}
let \(M\) be the number of vertices still to be inserted after
any initial unit edges. A path starts at zero, at the end of
initial edge number \(s\) with label \(2K+O+s+M\), or at a marked
tip of rank \(r\) with label \(K-r\) or \(K+M+1+r\).
If there are \(q\) initial edges, their indices must form a
permutation of \(1,\ldots,q\). We check the sources and the
placements as in Sections~\ref{low:arithmetic}
and~\ref{ten:arithmetic}. In particular we check the length of
every chain and the two permutations, one of the allocation
positions and the other of the incoming differences. For an
explicit labeling of a supplied list we also check the required
crossings and terminal labels.

For unbounded domains fix the parity of each length
\(x_i=2t_i+p_i\). Ordering is imposed by
\(t_{i+1}-t_i\ge[p_i>p_{i+1}]\). We check the initial
inequalities and prove that the hypotheses of each rule imply
all the conditions for its placement. We check the integer proof
tree from the root, accounting for every node and requiring that
no branch remain open and no part of the proof be left over.
For the rules with two successive quotients in the long-leg
construction we check the implications in two ways. We eliminate
the quotients by the remainder test of Section~\ref{low:arithmetic}
and, independently, use their defining integer inequalities.
Combinations in these trees have at most 32 terms, multipliers
below \(2^{63}\) and entries at most \(10^6\) in modulus, so
signed 128-bit sums suffice.

\subsection{Three preliminary ranges}\label{el:prelim}
Write \(B_s\) for the sum of the floor halves of the first \(s\)
lengths of~\eqref{el:list}.

\begin{lemma}\label{el:comp}
The list~\eqref{el:list} admits a hub-zero labeling in each of
the following ranges.
\begin{align*}
 &a\ge8,\quad 2x\le a+58,\\
 &a\ge20,\quad x\le2a,\quad 2x>a+58,\\
 &g\ge20,\quad 2x<3g,\quad x>2a,\quad B_6>5F(g).
\end{align*}
\end{lemma}
\begin{proof}
In the first range the number of lists is
\[
 \sum_{a=8}^{58}\binom{10+\lfloor(58-a)/2\rfloor}{10}
    =1\,018\,031\,196.
\]
We use 1\,531 orders of the whole legs. At each step try the
largest unassigned suffix sum for a high start or the smallest
for a low start. For the last leg try the remaining sum anywhere
in its interval. All 183\,262 lists left by this test occur in
a table of 388\,288 verified placements with one or two splits.
A second enumeration starts at the other end, fixing \(x\) and
taking the other lengths from \([\max(8,2x-58),x]\). In this
enumeration we check the labels and differences of every list.

In the last two ranges take any zero to three legs as a supplied
list. In the last range
\[
 2F(b)\ge F(a)+F(b)>F(g)\ge10,
\]
so any pair or triple has maximum at least 12. Thus the
required supplies follow from Proposition~\ref{prop:known}
in both ranges. Use one piece on each remaining leg, allowing
initial unit edges. For each nonfinal piece of width \(w\)
and rank \(r\), exclude \(r<0\), \(2r\ge w\) or \(4r+1=w\).
We impose the last restriction even for \(w=1\), where it is
unnecessary. For the final piece check the two endpoint bounds.
In each range we verify all \(2^{11}\) parity words twice,
deriving the affine coefficients once by first differences and
once by direct algebra. The two ranges use respectively 262\,528
and 329\,648 placements counted within their parity words, with
\(261\,481\,571\) and \(331\,462\,723\) placement nodes.
\end{proof}

Thus if \(j\ge21\) we may assume \(x>2a\). Indeed, otherwise
\(a\ge11\), and failure of the first bound gives
\(3a\ge2x-a>58\), whence \(a\ge20\).
We also exclude the last range of Lemma~\ref{el:comp}
whenever it applies.

\subsection{The second largest length at most 58}\label{el:small}
We recall the progression construction of
Section~\ref{ten:progressions} in the notation needed below.
Allocate a long path in \(d+1\) successive pieces, alternating
with \(d\) other paths, called satellites, of widths
\(z_0,\ldots,z_{d-1}\). The long path starts with difference \(M\)
from the hub or a mark and continues opposite each previous exit.
Let \(P_i\) be the total width removed just before satellite \(i\).
Choose an odd period \(D\) and increasing positive even numbers
\(t_i<D\) such that
\[
 t_{\pi(i)}=\min(2t_i,2D-2t_i)
\]
defines a permutation. For a bit \(e_i\) assign the difference
\(M-P_i-e_i z_i\) to satellite \(\pi(i)\), starting high if
\(2t_i<D\) and low otherwise. Use \(M-P_i-(1-e_i)z_i\) for the next
long piece. These are precisely the available differences.

When the long length increases by \(D\), increase \(P_i\) by
\(t_i\). The free endpoints at satellite \(j\) increase by
\(t_j/2\) and \(D-t_j/2\), so its rank is unchanged.
The exit formula of Section~\ref{ten:progressions} keeps
all long ranks constant as well. Test initial legality and
supply a separate placement at every positive-rank forbidden
midpoint on a nonterminal long piece.

\paragraph{The range \(j\le20\).}
There are \(\binom{28}{10}=13\,123\,110\) prefixes.
Choose five prefix entries of cut \(U\). For all
\(\binom{23}{5}=33\,649\) choices the six-leg table supplies
the five entries together with a leg of length \(m_0\) marked
at rank 15. Extend to \(m=2\ell+p\), \(p=0,1\),
allowing growth zero or growth at least 31 different from 61.
At cut \(k=U+\ell\) insert the other five entries and a continuation
of length \(k+b'\) from the mark. This gives
\[
 x=3\ell+p+U+b'.
\]
By Lemma~\ref{lem:rank} the mark keeps rank 15. For a fixed choice
of \(p,b'\), initial edges and placement,
all widths but that of the final ordinary piece are fixed.
The last piece is on the continuation and grows by one with \(k\).
The endpoints before every piece have slopes one and two, and
the suffix sums have slope one. Check constant ranks on fixed
pieces and nonnegative initial slacks and slopes on the last piece,
starting at the minimum cut specified for the placement. As in
Section~\ref{ten:short}, only cuts realized by the marked supply
are used. Taking growth at least 32 for equal parities or 63
otherwise now gives progressions of step three without exceptions.

For \(x\ge224\) the progressions starting at or below 223 cover
\(38\,991\,762\) of the \(39\,369\,330\) prefix and residue pairs.
For the 155\,524 prefixes with a missing residue take the ten
prefix entries as satellites with \(D=21\) and \(t_i=2(i+1)\).
For starts \(H_r\) in each residue \(r\) modulo \(D\), the largest
possible missed integer in that residue is \(H_r-D\).
Thus \(1+\max_r H_r-D\) is a common cutoff. Here each prefix
has cutoff at most 756. Starting at 224, the first enumeration
takes every value below this cutoff in an uncovered residue
class modulo three. This leaves \(37\,300\,103\) finite cases.
Of these, \(37\,116\,125\) have four or five supplied legs with
an offset placement on the other legs, and 183\,978 have
individual placements. The second
enumeration uses the individual starts modulo 21, leaving
\(31\,166\,375\) finite cases. In both enumerations we verify
all the supplied labelings used.

For \(x<224\) the count is
\[
 \sum_{j=2}^{20}(224-j)\binom{j+7}{9}=2\,698\,588\,620.
\]
We use the same marked construction, including admissible early
values. We also use doubling, Lemma~\ref{el:comp}, orders of
whole legs, four or five supplied legs with placements on the
remainder, and individual placements or explicit labelings.
The five may include \(x\). We exhaust the lists twice, once
in increasing order of the prefix and once in decreasing order
of its maximum.

\paragraph{The range \(21\le j\le58\).}
We have \(F(a)\le Q(x):=\lfloor(x-1)/4\rfloor\).
Distinguish the case \(d\le3,\ e\le5\), denoted by \(\mathcal E\).
Outside \(\mathcal E\), if \(j\ge30+F(e)\), supply the first five
and the first \(y\ge30+F(e)\) among \(f,\ldots,j\).
In \(\mathcal E\), if \(i\ge21\), supply the first four and the
first two entries at least 21 among \(f,\ldots,j\).
Both choices are allowed by Proposition~\ref{prop:strong}.
Otherwise supply the first four and the first \(y\ge21\)
among \(e,\ldots,j\), by Proposition~\ref{prop:known}.

Initially retain only the cut \(K\) of the supplied list and
the remaining lengths. Write these in order, from \(u\) through
\(z\), followed by \(x\). The entries from \(u\) through \(z\)
are in \([2,58]\). Let \(m(t)\) be the first entry at least \(t\)
among them, or 58 if there is none. The following are the precise
ranges used. In overlaps take the smaller applicable lower bound
for \(x\).

\begin{enumerate}[leftmargin=*]
\item Five remaining lengths, outside \(\mathcal E\).
Put \(m=m(30+F(u))\). We have \(u\ge4,\ y\le\min(m,x)\),
\(y\ge32,\ B_5\ge7\). Use
\[
 \begin{split}
 23\le K&\le5F(u)+F(m),\\
 x&\ge\max\{z,32,2(K-5F(u)),4(K-4F(u)-F(m))+1\}.
 \end{split}
\]
Indeed the last two bounds use \(F(y)\le F(x)\) and
\(F(a)\le Q(x)\) respectively.
\item Five remaining lengths, in \(\mathcal E\).
Then \(u=e\le5\), and both selected entries are between 21 and
\(\min(m(21),x)\). As \(B_4=4\), use
\[
 24\le K\le4+2F(m(21)),\qquad
 x\ge\max\{z,21,2\lceil(K-4)/2\rceil\}.
\]
\item Six remaining lengths, outside \(\mathcal E\).
Here \(z\le j\le29+F(e)\le29+F(u)\). Put
\(q=\min(m(21),29+F(u))\). Then \(y\le q\) and
\(F(y)\ge F(e)\ge z-29\). As in the first case use
\[
 \begin{split}
 4+\max(10,z-29)&\le K\le4F(u)+F(q),\\
 x&\ge\max\{z,21,2(K-4F(u)),4(K-3F(u)-F(q))+1\}.
 \end{split}
\]
\item Six remaining lengths, in \(\mathcal E\).
Here \(u=e\le5,\ z=i\le20,\ y=j\), so
\[
 14\le K\le33,\qquad x\ge\max\{21,2(K-4)\}.
\]
\end{enumerate}

For five remaining lengths use \(D=17,\ t=(6,10,12,14)\).
For six use \(D=31\) with \(t=(10,18,20,22,26)\) or
\((6,12,14,24,28)\). In the latter calculation one may add
an initial segment of the \(x\)-leg of length 59 or 60 to the
five supplied lengths, by Theorem~\ref{thm:supply}. Increase the
cut by the corresponding floor half and continue at rank 15,
starting low after 59 and high after 60.
Use a progression in every residue. Below their common bound,
take steps of six, checking individual terms or consecutive
blocks in each progression. A block uses a fixed placement with
even increments of all widths, so it suffices to check affine
slacks at both ends and test every possible integral root of a
forbidden equality.

The table gives the counts for the two possible numbers of
remaining lengths. Its first row counts choices of \(K\) and the
entries from \(u\) through \(z\). The finite terms include those
requiring further checks.
\begin{center}
\begin{tabular}{lrr}
\toprule
Remaining lengths&Five&Six\\
\midrule
Choices&17\,174\,568&9\,794\,800\\
Progressions&291\,967\,656&303\,638\,800\\
Finite terms&8\,353\,058\,465&5\,795\,892\,053\\
Terms requiring further checks&20\,971\,369&18\,884\,802\\
Expanded lists&123\,510\,127&2\,461\,615\,909\\
Lists requiring a final placement&11\,810\,012&4\,009\,247\\
\bottomrule
\end{tabular}
\end{center}
In the five-length column first try initial edges for all
\(0\le O\le6\), or doubling. For \(u=2\), only \(\mathcal E\)
is possible, with the first four lengths all two, so \(O\le2\).
Expand the outstanding terms in both columns over the omitted
lengths. Enumerate sorted supplied lists with the indicated cut,
all retained odd counts where imposed, and the selection bounds above.
In the first case, for example, require \(4\le e\le u\),
\(d\ge4\) if \(e\le5\), and
\[
 30+F(e)\le y\le\min\{x,m(30+F(e))\}.
\]
In this case deleting \(e\), or deleting \(y\) when \(e\ge21\),
leaves a supplied five of maximum at least 21. When a single
placement after deletion covers a whole group, its members do
not enter the count of expanded lists. In the second case take
\(d\le\min(3,u)\) and \(21\le y_1\le y_2\le\min(x,m(21))\)
with \(4+F(y_1)+F(y_2)=K\).

For six remaining lengths take \(21\le y\le\min(x,m(21))\).
Then \(e=\min(u,y)\), \(j=\max(z,y)\). Enumerate the first four
lengths with \(d\le e,\ B_4=K-F(y),\ 2a<x\). In \(\mathcal E\)
require \(z\le20\), and otherwise \(j<30+F(e)\).
One may omit lists already covered by Lemma~\ref{el:comp} or
doubling. On changing the supplied subset verify the multiset
difference, recompute its cut and check its supply by the stated
theorems or an explicit labeling. This includes deleting one
of six supplied lengths.

For each list still to be treated we can supply up to five of the
first ten lengths and, if desired, an initial segment of the last.
For the rank-15 construction we choose exactly five. If all five
are at most 20, we may use the short table and an allowed extension.
For a segment of length at least 59 the five are at most 58, so
Theorem~\ref{thm:supply} applies. Alternatively, with four or five
chosen lengths we verify the mark directly in the supplied labeling.
At every stage we compare the lists left by two separate
verifications, counting multiplicities. In the five-length
column no lists remain. In the six-length column both
verifications leave the same 349 lists. For these we check
explicit labelings on all \(129\,366\) edges. This proves the
assertion for \(j\le58\).

\subsection{Uniform bounds for four and five satellites}\label{el:margin}
For the unbounded ranges it is useful to replace the different
residue classes by one system of inequalities. Here is the
construction. In the notation of Section~\ref{el:small} let the
long path start at a low vertex of label \(K-r\), each satellite
at the hub, and suppose \(z_i\ge10\). Write \(C=M+2K\), put
\(t_{-1}=0,\ t_d=D,\ g_i=t_i-t_{i-1}\), and use any row below.
Each tuple stops at \(t_{d-1}\).
\begin{center}
\begin{tabular}{lcc@{\qquad}lcc}
\toprule
\(t\)&\(D\)&\(\eta\)&\(t\)&\(D\)&\(\eta\)\\
\midrule
\(6,10,12,14\)&17&\(13/2\)&\(10,18,20,22,26\)&31&\(15/2\)\\
\(2,4,8,14\)&15&\(15/2\)&\(6,12,14,24,28\)&31&7\\
\(2,4,8,16\)&17&\(11/2\)&\(10,14,20,26,28\)&33&7\\
&&&\(2,4,6,8,10\)&11&\(13/2\)\\
\bottomrule
\end{tabular}
\end{center}
For \(0\le i\le d\) define
\[
 R_i^*=r+\sum_{j<i}(1/2-e_j)z_j,\qquad
 w_i^*=\frac{g_iC}{D}-a_i-b_i,
\]
where \(a_0=2K,\ a_i=(1-e_{i-1})z_{i-1}\) for \(i>0\),
and \(b_i=e_i z_i\) for \(i<d,\ b_d=0\).

\begin{lemma}\label{el:tent}
The insertion is possible if
\begin{equation}\label{el:test}
 R_i^*\ge i/2,\qquad w_i^*\ge\lambda_iR_i^*+\eta,\qquad
 \lambda_i=2\ (i<d),\quad\lambda_d=1 .
\end{equation}
\end{lemma}
\begin{proof}
The permutation \(\pi\) in each row is a cycle. Denote the
opening side of satellite \(j\) by \(\sigma_j=1\) for high and
\(-1\) for low. Choose the parity \(\epsilon_i\) of the number of
long vertices before satellite \(i\), and put
\[
 D_i=-\epsilon_i-\sum_{j<i}\sigma_j(z_j\bmod 2).
\]
Since the long path opens high, the two endpoints at this stage
are \(K+1+(P_i+D_i)/2\) and \(K+M-(P_i-D_i)/2\).
Allow the satellite ranks
\[
 p_i=e_i F(z_i-1)+(1-2e_i)s_i,\qquad s_i=0,1,2.
\]
These are legal. In width \(4h+1\ge10\) the excluded rank \(h\)
is at distance at least three from both extreme ranks.

Set \(E_i=P_i+2K+e_i z_i\). Equating the assigned difference
at \(i\) to the required first label of \(j=\pi(i)\) gives
\begin{equation}\label{el:orbit}
 E_j=2\sigma_j E_i+(1-\sigma_j)(C-1)
            +e_jz_j-2p_j+\sigma_jD_j .
\end{equation}
The product of the multipliers has modulus \(2^d\), so there
is a unique rational solution. Integrality implies
\(P_i\equiv D_i\pmod2\), giving exactly the chosen parities.
The long widths are \(w_0=P_0,\ w_i=P_i-P_{i-1}-z_{i-1}\)
for \(0<i<d\), and \(w_d=M-P_{d-1}-z_{d-1}\).
The long ranks satisfy \(R_0=r\) and
\[
 R_{i+1}=R_i+(1-e_i)z_i
       -F\bigl(z_i+[(-1)^{\epsilon_i}=\sigma_i]\bigr),
\]
by the exit formula in Section~\ref{ten:progressions}.

Fix the parities of the \(z_i\), the bits \(e_i\) and \(C\bmod D\).
For each choice of \(\epsilon_i,s_i\), integrality and the errors
\[
 d_i=2(R_i-R_i^*),\qquad h_i=D(w_i-w_i^*)
\]
depend only on these discrete data. Indeed \(e_i z_i-2p_i\)
depends only on parity and the choice of rank, and increasing
\(C\) by \(D\) increases \(E_i\) by \(t_i\) in~\eqref{el:orbit}.
The rank recurrence gives \(|d_i|\le i\), so \(R_i\ge0\).
Retain integral solutions with
\[
 2D+D\lambda_i d_i-2h_i\le2D\eta\qquad(0\le i\le d).
\]
Then~\eqref{el:test} implies \(w_i\ge\lambda_iR_i+1\).
For \(i<d\) a forbidden midpoint deletes at most the rows with
\[
  2D d_i-h_i=D(w_i^*-4R_i^*-1).
\]
Thus it suffices to check that deleting one value in each of the
\(d\) columns \(2D d_i-h_i\) cannot delete all rows.

We check all \(\sum D\,4^d=121\,088\) cases, where the sum
is over the seven rows of the table. One verification solves the
signed recurrences directly. The other takes a representative
of each case and recovers the positions from the interval ends
and the assigned differences. In both verifications we enumerate
the \(6^d\) choices above. Choose an unused column. For each value
present in it, delete the rows with that value and repeat with the
surviving rows and unused columns. An absent value deletes nothing.
One can stop as soon as the sum of the largest multiplicities
in the unused columns is less than the number of surviving rows.
This proves that a placement avoiding all forbidden midpoints
exists.
\end{proof}

\begin{example}
Take ten lengths 61 and one length 2099. Supply six of the equal
legs by Theorem~\ref{thm:supply}. We have $K=r=180$, $M=2343$
and $C=2703$. In the first row of the table take all $e_i=1$.
Then $R_i^*=180-61i/2$ and the nominal widths are
$533,575,257,257,477$, satisfying~\eqref{el:test}.
Take all $\epsilon_i=0$ and satellite ranks $30,28,30,29$.
Equation~\eqref{el:orbit} gives $P=(532,1169,1488,1805)$.
Thus the long leg has successive widths and starting ranks
\[
 (532,180),\ (576,150),\ (258,120),\ (256,89),\ (477,59).
\]
All five pieces start high. The satellites start low, low, high,
low, respectively. Their incoming differences in the order
$2,3,1,0$ are $M-P_i-61$ for $i=0,1,2,3$. The joins on the
long leg account for the four differences $M-P_i$.
\end{example}

We need a variant in which a satellite continues a previously
supplied leg. Use \(t=(10,18,20,22,26)\), \(D=31\), \(r=K\).
Let satellite \(m=0\) or \(1\) start at a low label \(A\)
instead of at zero. Add \(\gamma_i A/31\) to \(w_i^*\) in
\eqref{el:test}, where
\[
 \gamma=\begin{cases}
 (-2,-14,12,12,24,-32)&m=0,\\
 (-8,6,-14,48,-28,-4)&m=1.
 \end{cases}
\]
To see this, replace \(E_i\) on the right of~\eqref{el:orbit}
by \(E_i-A[j=m]\). The partial sums
\(\beta_i=\sum_{\ell=0}^i\gamma_\ell\) satisfy
\(\beta_5=0,\ \beta_j=2\sigma_j(\beta_i-31[j=m])\).
Consequently \(E_i\) increases by \(\beta_i A/31\).
Take \(\mu=6\) for \(m=0\) and \(\mu=24\) for \(m=1\).
In comparison with the unmodified calculation at \(C+\mu A\),
the changes in \(E_0,\ldots,E_4\) are
\[
 \left(\frac{\beta_i-\mu t_i}{31}A\right)_{i=0}^4
 =\begin{cases}
 A(-2,-4,-4,-4,-4)&m=0,\\
 A(-8,-14,-16,-16,-20)&m=1 .
 \end{cases}
\]
The terminal value \(C\) changes by \(-\mu A\), also even.
Thus integrality and all parities agree. The nominal and actual
widths change by the same amounts, and the ranks are unchanged.
The preceding finite test at the shifted residue proves the variant.

\subsection{Two further supply bounds}\label{el:seveneight}
For \(2\le u\le58\) put
\[
 \tau(u)=
 \begin{cases}
 100&u\le11,\\
 109&12\le u\le13,\\
 128+19F(u)&14\le u\le58.
 \end{cases}
\]
In particular
\begin{equation}\label{el:tau}
 18F(u)+1\le\tau(u),\qquad
 \tau(u)-1\le\min\{678,214+16F(u)\}.
\end{equation}

\begin{lemma}\label{el:supply}
Let \(2\le a\le b\le c\le d\le e\le u\le y\).
The seven lengths are supplied if \(u\le58,\ y\ge\tau(u)\),
or if \(u\le9,\ y\ge59\).
The eight lengths obtained by including \(v\in[u,y]\) are
supplied if \(v\le9,\ y\ge100\), or if \(v\le19,\ y\ge1585\).
\end{lemma}
\begin{proof}
For seven lengths with \(u\le13\), and eight with \(v\le9\),
we use tables of explicit labelings.
A row with last length \(n\) and tip rank \(r\) covers \(y=n\).
It also covers \(y-n>2r\) provided \(r=0\) or \(y-n\ne4r+1\).
By Lemma~\ref{lem:rank} it suffices to check up to
\(n+4r+1\) using any one row for that prefix to bound the test.
The table gives the counts. We check every row and exhaust
the possible prefixes in two separate verifications.
\begin{center}
\begin{tabular}{ccrrr}
\toprule
Prefix size&Prefix maximum&Minimum \(y\)&Prefixes&Rows\\
\midrule
6&\(2\)--\(9\)&59&1\,716&15\,406\\
6&\(10,11\)&100&3\,289&17\,137\\
6&\(12,13\)&109&7\,371&93\,411\\
7&\(2\)--\(9\)&100&3\,432&36\,780\\
\bottomrule
\end{tabular}
\end{center}

Suppose \(14\le u\le58\), and put \(m=F(u)\).
Choose the least integer \(n\ge30+F(e)\) with \(n\equiv y\pmod2\),
using 59 as the lower bound in case \(\mathcal E\).
Since \(e\le58\), \(n\ge e\). Supply the first five and \(n\)
at cut \(k=B_5+F(n)\), marking the last tip at rank 15
by Theorem~\ref{thm:supply} and Proposition~\ref{prop:strong}.
Write \(\sigma=n\bmod2,\ \ell=F(u+1-\sigma)\), and let
\[
 h=\min\{F(u-1),k-3,k+15-\ell\}.
\]
This is nonnegative since \(k\ge20,\ \ell\le30\). Decrease \(h\)
by one if \(4h+1=u\), and put \(c_0=k-h\). We have
\(c_0\ge3,\ 15+c_0\ge \ell\), and
\[
 c_0\le\max\{k-F(u-1),16\}.
\]
Indeed a decrease cannot occur at \(h=F(u-1)\).
Lemma~\ref{ten:path} with attachment at the hub now adds \(u\)
and brings the marked length to \(w=n+4c_0+32\), or to \(w+2t\)
for \(0\le t\le2\). In case \(\mathcal E\), \(k\le36\) and
\(c_0\le32\), so \(w-1\le219\). Otherwise
\(n\le31+m,\ k\le5m+F(31+m)\), giving
\[
 w-1\le66+17m+4F(31+m)\le128+19m.
\]
Thus \(y\ge\tau(u)\) gives \(y\ge w\) by parity.
Write \(y-w=6q+2t,\ 0\le t\le2\). Use \(n+2q\) in the
six-leg supply, keeping \(h\) fixed. Both \(k,c_0\) increase by
\(q\), giving exactly the required length.

For the last assertion take \(n=59\) or \(60\) of the parity
of \(y\), with \(k,\sigma,\ell\) as above. Apply
Lemma~\ref{ten:path} twice, first adding \(u\) and then \(v\),
with respective starting ranks \(F(u-1),F(v-1)\) on these
legs. These extreme ranks are legal. After the first operation
with parameter zero the length, cut and terminal rank are
\[
 n'=n+4c_0+32,\quad k'=k+2c_0+16+F(u),\quad
 r'=2c_0+15+u-\ell,\qquad c_0=k-F(u-1).
\]
Put \(c_1=k'-F(v-1)\). Here \(34\le k\le75,\ c_0\ge25,\ c_1\ge11\),
and \(\lceil v/2\rceil\le10\), so both operations are legal.
Using \(m=F(u)\le9,\ k\le30+5m,\ c_0\le31+4m,\ u-\ell\le m+1\)
gives
\[
 \begin{split}
 W&=n'+4c_1+2r'+2\\
  &=n+16c_0+4k+128+4m+2(u-\ell)-4F(v-1)
   \le810+86m\le1584.
 \end{split}
\]
Write \(y-W=22q+2t,\ 0\le t\le10\). Increasing the initial
\(n\) by \(2q\) increases \(n',c_1,r'\) by \(6q,3q,2q\)
respectively. The second operation with parameter \(t<c_1\)
therefore gives \(y\).
\end{proof}

\subsection{Auxiliary offsets}\label{el:offset}
We give the offset bounds needed for \(j\ge59\). We refer to the
five families by the letters in parentheses. In each assertion
the lengths are listed in increasing order, with equality allowed.
Write \(S\) for the offset.

\begin{lemma}\label{el:offsetlem}
An offset filling exists in each of the following cases.
\begin{enumerate}[leftmargin=*]
\item[(G)] For three lengths \(a',b',c'\) with \(a'\ge10,\ c'\ge59\),
\[
 34\le S\le2F(a')+F(b')+F(c').
\]
\item[(Q)] For four lengths \(a',b',c',d'\) with \(a'\ge20,\ d'\ge59\),
\[
 34\le S\le\min\{c',6F(a')+F(c'),42F(a')+12\}.
\]
\item[(P)] For the same four lengths with \(c'\le24F(a')+1\),
\[
 34\le S\le\min\{d',6F(a')+F(d')\}.
\]
\end{enumerate}
For four lengths \(A_0,\ldots,A_3\) with \(A_0\ge10\), fix
\(s\in\{1,2,3\},\ T=A_s\), and suppose
\[
 T\ge100,\qquad 56\le S\le6F(A_0)+F(T),\qquad
 3S\le3F(T)+T-1 .
\]
An offset filling exists under either further condition below.
\begin{enumerate}[leftmargin=*]
\item[(T)] \(A_{s-1}\le58\), with \(T\le1584\) also required
if \(s=2,\ A_1\) is odd and \(A_0\le19\).
\item[(W)] \(59\le A_{s-1}\le\min\{678,214+16F(A_0)\}\)
and \(S\le174+F(T)\).
\end{enumerate}
\end{lemma}
\begin{proof}
Use Section~\ref{el:checks} for each parity word, taking the
lengths and \(S\) as variables. The direct placements start at
zero and use at most three splits. The four-length calculations
also allow the four-length bounds of Section~\ref{ten:four},
or removal of a length \(b''>2S\) with \(b''\ne4S+1\)
followed by (G) at offset \(S+F(b'')\), with all hypotheses
tested there. Indeed a strip on \([S+1,S+b'']\) starting high
at rank \(S\) pays \(b''\) from zero. All its edges cross
\(S+F(b'')\), so the remaining insertion works even with
\(1,\ldots,S\) absent.

The table gives the numbers of domains, rules and nodes at
which a rule is applied.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Family&Domains&Rules&Rule nodes\\
\midrule
G&8&2\,685&18\,857\\
Q&16&12\,572&453\,183\\
P&16&28\,398&1\,307\,252\\
T&56&29\,371&556\,547\\
W&48&50\,077&1\,794\,410\\
\bottomrule
\end{tabular}
\end{center}
For (T) at \(s=2\) with \(A_1\) odd, separate \(A_0\ge20\)
from \(10\le A_0\le19,\ T\le1584\). For (W) the computations
allow the larger bounds 683 and \(219+16F(A_0)\), retaining
\(214+16F(A_0)\) for \(s=3\) and parity word 1011.
\end{proof}

\subsection{Choosing a long leg for the supplied list}\label{el:five}
From now on \(j\ge59\). We give the rules for the two choices
of a long leg to be supplied. Supply \(a,b,c,d,e,y\), where
\(y=f\) or \(y=j\), \(y\ge59\). Put \(K=B_5+F(y)\), denote
the remaining lengths by \(u\le v\le w\le z\le x\), and let
\(C=2K+u+v+w+z+x\). In both applications \(u\ge10\).
The following rules depend on the omitted lengths only through
the displayed bounds.

\begin{enumerate}[leftmargin=*]
\item Use a placement with up to three splits and optional initial
unit edges, testing \(0\le O\le6\) whenever the odd count is needed.
\item Use Lemma~\ref{el:tent} with \(r=K\), long path \(x\)
and satellites \(u,v,w,z\) in any order.
\item Put \(\delta=y\bmod2\). Supply the first five and
\(n=y+\delta\) anew. Theorem~\ref{thm:supply} gives an even leg
with low tip of rank 15 at cut \(K'=K+\delta\). Continue by
\(x-n\) from this tip, using \(u,v,w,z\) in any order and then
\(y\) as satellites. This restores \(y\) as a whole leg.
Use Lemma~\ref{el:tent} with \(C'=C+\delta\) and last bit
zero. We can bound \(y\) above by \(Y=u\) for \(y=f\) and by
\(Y=2K-9\) for \(y=j\), since \(B_5\ge5\).
In the first verification we also require \(x>Y\). For a
sufficient test replace \(C'\) by \(C\), \(K'\) by \(K+1\)
in the first width, and \(y\) by \(Y\) in the last width and
the upper bound on the final rank. Indeed the last bit is zero,
so \(y\) does not reduce earlier widths, and
\(R_5^*=R_4^*+y/2\ge5/2\) if \(R_4^*\ge2\).
Before these substitutions the nominal long widths sum to
\(x-n\), so positivity gives \(x>n\). In the second verification
we check this directly for the actual \(y\).
\item For \(y=j\), another option is to choose an integer
\(11\le U\le2K-10F(u)-60\), set \(D'=2F(U)\), and supply the
first five and \(n=y-\delta-D'\). Since \(B_5\le5F(u)\),
\(n\ge60\), and \(e\le58\) in this application. The new cut is
\(K'=K-D'/2\). Use \(x\) from the hub, \(u,v,w,z\) as ordinary
satellites, and one satellite of length \(D'+\delta\) from the
tip at \(K'-15\), restoring \(y\). Use the variant following
Lemma~\ref{el:tent} with \(C'=C+\delta\). Test both \(D'=U,U-1\)
and both values of \(\delta\). These tests suffice since \(D'\ge10\).
We take the marked satellite with bit one in position
\(m=0\) or \(1\). If the first ordinary satellite has width \(z'\)
and bit \(p'\), the two choices for \(U\) are the upper bound
above and \(K-4+m(1-2p')F(z')\), subject to both bounds.
\end{enumerate}

\paragraph{The case \(f\ge59\).}
Take \(y=f,\ (u,v,w,z)=(g,h,i,j)\). Then
\begin{equation}\label{el:af}
 u\ge59,\qquad 34\le K\le6F(u),\qquad 4K\le20F(u)+x-1 ,
\end{equation}
using \(4F(a)\le x-1\). We show that we can restrict
\(u,v,w,z\) to \([59,2K]\cup\{4K+1\}\).
Call a length \(b'\) admissible here if \(b'>2K,\ b'\ne4K+1\).
As in Lemma~\ref{el:offsetlem}, it can be added to the supply,
giving cut \(K+F(b')\). If \(u\) is admissible, this cut is
at most \(2F(u)\), so the first case of the four-length bound
in Section~\ref{ten:four} applies to \(v,w,z,x\).

Suppose \(u\le2K\), and write \(h'=\min\{F(u-1),K-2\}\).
This is a legal starting rank, since \(4(K-2)+1>u\).
Use the hub for both vertices in Lemma~\ref{ten:path}, with
attachment of \(u\) at rank \(h'\). Since \(\lceil u/2\rceil\le K\),
we may add \(u,w\) whenever
\[
  w\ge12K-8h'+5+2F(u).
\]
If instead \(u=4K+1\), start \(w\) by a strip of width \(2K+1\)
at rank \(K\), giving cut \(2K\) and a high tip of rank \(K\).
Apply Lemma~\ref{ten:path} there, attaching \(u\) at the hub
with rank \(K-1\). Its parameters are \(c_0=K+1,\ \ell=2K\),
so this works for
\[
 w\ge2K+1+8(K+1)+4K+5+2\lceil u/2\rceil=18K+16.
\]
In either event \(F(w)\ge K\) and the cut
\(K+F(u)+F(w)\le2F(v)+F(z)+F(x)\) permits (G) on \(v,z,x\).

Below these bounds, if \(w\) is admissible, add it to the supply.
Then \(S=K+F(w)\le z,\ S\le6F(u)+F(z)\).
When \(u\le2K\) we have \(h'\ge F(u)-2\), whence
\(S\le7K-3F(u)+10\le39F(u)+10\). When \(u=4K+1\) we have
\(S\le10K+7\) and \(F(u)=2K\). Thus (Q) applies to \(u,v,z,x\).
If \(w=4K+1\) and \(2K<v<w\), add \(v\) instead and apply
(Q) at \(S\le3K\) to \(u,w,z,x\). This leaves \(u,v,w\)
as claimed. Finally if \(z\) is admissible, add it and apply
(P) to \(u,v,w,x\), since \(w\le4K+1\le24F(u)+1\),
\(K+F(z)\le x\) and \(K+F(z)\le6F(u)+F(x)\).

It remains to check~\eqref{el:af} with the indicated restriction.
If a final block of \(u,v,w,z\) has value \(4K+1\), its size
\(1,2,3,4\) gives respectively \(16,8,4,2\) parity words.
For \(z\le2K\), separate \(K\le5F(u)\) from \(K>5F(u)\)
with \(2x\ge3u\), giving two sets of 32 words.
The omitted case \(K>5F(u),\ 2x<3u\) was settled by
Lemma~\ref{el:comp}. The first three constructions in this
subsection cover the resulting 94 domains. The verification uses
172\,862 rules and \(22\,633\,516\) rule nodes.

\paragraph{The case \(f\le58,\ g\ge10,\ j\ge\tau(f)\).}
Choose the first \(y\ge\tau(f)\) among \(g,h,i,j\).
Supply the first six and \(y\) by Lemma~\ref{el:supply}.
Write \(A_0,\ldots,A_3\) for the other lengths and let \(T=A_s\)
be the first at least \(\tau(f)\). Then \(y\le T\) and
by~\eqref{el:tau} the cut \(S=B_6+F(y)\) satisfies
\[
 56\le S\le6F(f)+F(T),\qquad
 3S\le18F(f)+3F(T)\le3F(T)+T-1.
\]
If \(s=0\) then \(6F(f)\le4F(T)\), so \(S\le5F(T)\) and
Section~\ref{ten:four} applies. If \(s>0,\ A_{s-1}\ge59\),
use (W) by~\eqref{el:tau}, since \(A_{s-1}<\tau(f)\)
and \(S\le174+F(T)\). Otherwise use (T), with one exception.

For that exception \(s=2,\ A_0\le19,\ A_1\le58,\ T\ge1585\)
and \(A_1\) is odd.
Here \(A_0=g,\ A_1=h,\ y=i,\ T=j\).
Supply the first seven and \(T\) by Lemma~\ref{el:supply}.
The cut is at most \(7F(g)+F(T)\le2F(h)+F(y)+F(x)\),
since \(5F(g)\le45\) and \(y\ge100\).
Apply (G) on \(h,y,x\).

\subsection{Small sixth or seventh length}\label{el:narrow}
Two cases remain with \(f\le9\).

\paragraph{The case \(f\le9,\ 59\le j\le99\).}
Supply the first six and the first \(y\ge59\) in \(g,h,i,j\)
by Lemma~\ref{el:supply}. Denote the other lengths by \(A,B,C,x\).
Put \(t\) equal to the first entry at least 59 in \(B,C,99\).
Then \(C\le99,\ y\le\min(t,x)\) and
\[
 35\le K=B_6+F(y)\le6F(f)+F(y).
\]
If \(A\ge10\), let \(T\) be the first entry at least 59 in
\(A,B,C,x\). Then \(y\le T\), and
\[
 K\le24+F(T)\le\min\{5F(A)+F(T),4F(A)+F(T)+Q(x)\}.
\]
If \(T=A\) then \(K\le5F(A)\). If \(T=C\) in third position
then \(T\le99,\ K\le73\). Thus Section~\ref{ten:four} applies,
including its second further range when only \(x\) is at least
59 and \(x\le209\).

For \(A\le9\), the first further range there leaves only
\begin{equation}\label{el:small4}
 5F(A)<K-\min\{F(t),F(x)\}\le6F(A).
\end{equation}
For \(5F(A)<K-F(t)\le6F(A)\) there are 88\,400 choices of
\((A,B,C,K)\). For each we have seven progressions starting at
\(H,\ldots,H+6\), as in Section~\ref{ten:progressions}.
It remains to check the values below \(H\) in this case.
For \(K-F(t)\le5F(A)\) only \(x<2(K-5F(A))\) is needed.
In both cases start at \(\max(59,C,2(K-6F(A)))\).
The finite calculation verifies \(47\,837\,739\) placements
and leaves 851 tuples.

For these expose \(f\), taking \(2\le f\le A\).
Supply \(a,\ldots,e,y\) at cut \(S=K-F(f)\).
For the odd count \(O\) of these six it suffices to take
every possibility for which some \(59\le y\le\min(t,x)\)
satisfies
\[
 0\le r=O-(y\bmod2)\le5,\qquad
 5\le S-F(y)\le(5-r)F(f)+rF(f-1).
\]
Indeed each odd entry among the first five has floor half
at most \(F(f-1)\) if \(f\) is even and at most
\(F(f)=F(f-1)\) otherwise. We verify 925 doublings and
1\,041 placements on \(f,A,B,C,x\), exhausting these choices.

\paragraph{The case \(g\le9,\ j\ge100\).}
Supply the first seven and the first \(y\ge100\) among \(h,i,j\)
by Lemma~\ref{el:supply}. For the remaining \(w,z,x\) denote
the first entry at least 100 by \(t\). We have
\[
 57\le K=B_7+F(y)\le\min\{7F(w),28\}+F(t).
\]
If \(t=w\), apply (G). Otherwise for
\(K\le6F(w)+F(t)\) apply the triple bounds in
Lemma~\ref{low:triples} and Section~\ref{ten:seven}.
More explicitly, use row B of Section~\ref{ten:seven} when the
first entry at least 100 is in second position, and its row C
when it is in third position with \(z\ge21\). In both cases
\(K-F(t)\le\min(6F(w),28)\). For \(z\le20\) use row D of
Lemma~\ref{low:triples} through \(4F(w)+F(x)\), then T or R
of that lemma through \(5F(w)+F(x)\),
and then T or R of Section~\ref{ten:seven}.
Here \(Q(x)\ge F(w)\) when \(z\le20\).

The remaining interval
\[
 6F(w)+F(t)<K\le7F(w)+F(t)
\]
requires \(w\le9\), since \(6F(w)<28\). Use
Section~\ref{el:checks} for all eight parity words in each
of \(z\ge100\), \(z\le52,\ 100\le x\le179\), and
\(53\le z\le99\) (families Z2, Z3, Z4).
For \(z\le52,\ x\ge180\) take the 11\,160 progressions
\(x=x_0+12q,\ K=K_0+6q,\ q\ge0,\ 180\le x_0\le191\).
On each progression the difference \(K-F(x)\) is constant.
We use at most two splits, with half-widths affine in \(q\).
Test the initial slacks, their slopes and every possible
integral midpoint as before. This exhausts the interval.

\subsection{The remaining range}\label{el:last}
It remains to consider \(10\le f\le58,\ 59\le j<\tau(f)\).
Apply Section~\ref{el:five} with \(y=j\),
\((u,v,w,z)=(f,g,h,i)\), and put \(m=F(u)\). Since
\(5\le B_5\le\min(5m,4m+Q(x))\), we have
\begin{equation}\label{el:left}
\begin{gathered}
 10\le u\le58,\qquad u\le v\le w\le z\le x,\qquad x\ge59,\\
 \max\{34,F(z)+5\}\le K\le5m+F(x),\qquad
 4K\le16m+4F(x)+x-1,\\
 z\le19m+127,\qquad 2K\le29m+127,\qquad K\le13m+107 .
\end{gathered}
\end{equation}
For the last line use \(z\le y\le19m+127\) and \(m\le29\).
If \(u\le13\), then \(y\le108\). Consequently the following
three sets of 32 parity domains suffice.
\[
\begin{array}{ll}
 \mathrm{Lq}&K\le6m,\\
 \mathrm{Lh}&K>6m,\ u\le13,\ z\le108,\ K\le5m+54,\\
 \mathrm{Lk}&K>6m,\ u\ge14.
\end{array}
\]
We use the four rules of Section~\ref{el:five} and a fifth
rule fixing all five lengths and \(K\). For the fifth rule we
require equality in every coordinate. We verify each such tuple
separately as follows.

Take all \(0\le O\le6\). Try doubling or a placement at
\((K,O)\). Otherwise enumerate
\[
 \max\{z,59\}\le y\le\min\{x,\tau(u)-1\},\qquad
 b_0=K-F(y),\qquad o=O-(y\bmod2),
\]
retaining \(5\le b_0\le\min(5m,4m+Q(x)),\ 0\le o\le5\).
For \(v\ge20,\ 2x<3v,\ b_0+m>5F(v)\), apply
Lemma~\ref{el:comp}, recalling that \(x>2a\) by
Section~\ref{el:prelim}. Every other possibility is checked by one
of the following operations.
\begin{enumerate}[leftmargin=*]
\item Keep \(y\) supplied or exchange it with \(x\), or with
\(z\) if \(z\ge59\), adjusting the cut and odd count by the
floor halves and parities.
\item Take \(\ell=y\) or \(x\) and supply the first five with a
segment \(59\le p<\ell\) by Theorem~\ref{thm:supply}. Use cut
\(b_0+F(p)\), odd count \(o+(p\bmod2)\), and the continuation
\(\ell-p\) from rank 15 along with \(u,v,w,z\) and the unused
length from \(x,y\).
\item Expose \(e\), taking all \(2\le e\le u\) satisfying
\[
 4\le b_0-F(e)\le\min\{4F(e),3F(e)+Q(x)\},\qquad
 0\le o-(e\bmod2)\le4.
\]
These bounds hold by the order of the four shortest lengths
and \(4F(a)\le x-1\). Supply \(a,b,c,d,y\), or \(a,b,c,d,e\)
when \(e\ge21\), by Proposition~\ref{prop:known}.
\end{enumerate}
Each operation requires a verified placement on all remaining
lengths. In each of two verifications we collect the fixed
tuples from all the rules, including unused rules. We compare
both lists with a separate enumeration of the points specified
by the fifth rule and with the list of tuples supplied for the
final check. For each expansion we check the placement conditions
and independently verify the labels of the inserted vertices and
the differences on the new edges. The counts include repeated uses.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Family&Rules&Rule nodes&Fixed tuples&Doublings&Placements\\
\midrule
Lq&148\,636&24\,838\,059&21&19&150\\
Lh&371\,813&57\,116\,653&2\,534&1\,183&35\,763\\
Lk&1\,120\,021&245\,949\,050&25\,433&11\,816&2\,935\,822\\
\bottomrule
\end{tabular}
\end{center}
All tuples are accounted for. The only induction used was the
doubling step on a smaller sum. This completes the proof of
Theorem~\ref{thm:hub}.\hfill\(\square\)
\section{Ordinary graceful labelings}\label{sec:ordinary}

Write $2\le x_1\le\cdots\le x_d=N$ for the nonunit lengths. We
are now free to change the hub label. Unless we give a hub-zero
labeling directly, we find a supplied sublist whose complement is
hub-zero and apply Lemma~\ref{lem:glue}(ii). We put all unit legs
in the complement. By Theorem~\ref{thm:hub}
we may always leave up to eleven nonunit legs in this group. For
some larger groups we shall give separate hub-zero labelings.

\subsection{Twelve to sixteen legs}

For $d=12$ supply one leg. For $13\le d\le15$ and $N\ge13$
supply any four including a longest leg. For $d=16$ and $N\ge21$
supply any five including a longest leg. These are all instances of
Proposition~\ref{prop:known}.

For the remaining cases we use two tables of supplied lists. They
contain $926$ fours from $[2,12]$ and $32\,958$ fives from $[2,20]$. Each table
entry gives all labels, in order on the legs. We call a list
\emph{avoiding} if no sublist occurs in the relevant table. This
property is relative to the table. A missing entry need not be
impossible to supply.

The following computation uses the fours in the first three rows
and the fives in the last. The last three columns partition the
avoiding lists by the number of legs supplied separately. A zero
means a direct hub-zero labeling of the whole list.
\[
\begin{array}{crrrrrr}
\toprule
 d& \text{upper bound on }N &\text{lists}&\text{avoiding}&0&2&3\\
\midrule
13&12&1\,144\,066&507&507&0&0\\
14&12&1\,961\,256&580&1&579&0\\
15&12&3\,268\,760&658&2&522&134\\
16&20&2\,203\,961\,430&7755&7755&0&0\\
\bottomrule
\end{array}
\]

To find the avoiding lists, start with all sorted lists of the size
of a table entry and remove the entries in the table. At each
subsequent step append one length in sorted order to each avoiding
list. Keep the result if all its one-position deletions are
avoiding. Indeed, any occurrence of a table entry survives deletion
of a position outside the occurrence. This proves the recursion,
also when lengths coincide. For each of the 9500 exceptions we check
the supplied part, if any, and the hub-zero labeling of its
complement directly, including complements of more than eleven legs.
A second computation checks the same choices and constructs the
combined labelings.

\subsection{Twelve comparable lengths}

\begin{lemma}\label{lem:twelve}
Twelve nonunit lengths of minimum $a\ge8$ and maximum $b$ with
$2b\le a+58$ admit a hub-zero labeling.
\end{lemma}
\begin{proof}
Here $a\le58$. For fixed $a$, put $u=F(a+58)$.
The eleven remaining entries range from $a$ to $u$. This gives
\[
  \sum_{a=8}^{58} \binom{11+u-a}{11}=3\,104\,160\,696
\]
sorted lists. Use Lemma~\ref{lem:pieces}, first with a single
piece for each leg. The following test keeps the number of
operations small.

For a proposed allocation order let $w_i$ be the widths and $D_i$
their suffix sums. Start with $[L,H]=[1,D_1]$. At each step except
the last, try either the largest unused $D_j$ as first label from
the high end, or the smallest unused $D_j$ from the low end.
The ranks to test are $H-D_j$ and $D_j-L$, respectively. Require
\eqref{eq:legal}, delete the chosen sum and shorten the interval
at its two ends as in Lemma~\ref{lem:strip}. At the last step test
whether the remaining sum belongs to the interval. This is a
sufficient test. The hub is zero, so the first label of each leg
is its incoming difference.

We try 2093 allocation orders. For each list on which they all
fail we use a table of decompositions into pieces. A decomposition
may begin $p$ legs with stubs. If the total length less $p$ is $m$,
the stubs use
$m+1,\ldots,m+p$ and we allocate the rest on $[1,m]$.
Each piece specifies its width, side, predecessor if any, allocation
position through a permutation, and signed incoming difference
through an index in the suffix sums. Check that the chains have the
required lengths, including the stubs, and that both permutations
are complete. A piece starts from zero, a stub or a preceding
exit. Apply Lemma~\ref{lem:pieces} to check every entry.

The enumeration by minimum covers all lists, using the table
after the order test in 146249 cases. A second enumeration
fixes the maximum, so the other eleven entries lie in
$[\max(8,2b-58),b]$. It uses all 273663 entries of the table
first, even where an order of whole legs would suffice, and
applies the order test elsewhere. It constructs the actual labels
and checks both permutations. As a check on the total, for fixed $a$ reflect
and reverse the last eleven entries in $[a,u]$. The two tails sum
to $11(a+u)$, giving
\[
  \frac12\sum_{a=8}^{58}\binom{11+u-a}{11}
          \bigl(2a+11(a+u)\bigr)=841\,612\,680\,216
\]
edges, as in the direct computation.
\end{proof}

\subsection{Short sublists}

\begin{lemma}\label{lem:short17}
For entries in $[2,20]$ the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every list of seventeen is hub-zero, contains a supplied six,
or contains a supplied five with hub-zero complement.
\item Every list of fifteen contains a supplied six or a hub-zero twelve.
\end{enumerate}
\end{lemma}
\begin{proof}
We use four tables of explicit labelings. The fives are those used
above at $d=16$.
\[
\begin{array}{lrr}
\toprule
\text{type}&\text{records}&\text{edges}\\
\midrule
\text{supplied five}&32\,958&1\,824\,519\\
\text{supplied six}&16\,829&883\,938\\
\text{hub-zero twelve}&987\,272&108\,952\,612\\
\text{hub-zero seventeen}&9\,287&685\,345\\
\bottomrule
\end{array}
\]
Verify the labels and differences, and the cut in the first two
rows. The last row gives exactly the seventeen-lists avoiding the
fives, by the deletion recursion above. A twelve with minimum
at least 8 is also available by Lemma~\ref{lem:twelve}, since its
maximum is at most 20.

For seventeen positions test for a supplied six, for a five in
the first table whose complement is available, or for a direct
seventeen. For fifteen test for a supplied six, for a last twelve
of minimum at least 8, or for a first twelve in the table.
All $\binom{35}{17}=4\,537\,567\,650$ and
$\binom{33}{15}=1\,037\,158\,320$ lists, respectively, pass.

The tests can be made without visiting every leaf of a search
tree. Grow a sorted prefix, keeping the set of lengths which
complete five of its positions to a listed six. Appending a
length in this set covers the whole branch. Otherwise update the
set by considering the choices of five positions ending in the new
position. Once a covered sublist is certain, count the ways to fill
the remaining $k$ positions with $s$ possible lengths by
$\binom{s+k-1}{k}$.

In increasing order we also stop when a comparable twelve and the
required complementary positions are guaranteed. A second
enumeration proceeds in decreasing order and stops early only on
finding a supplied six. For fifteen entries this enumeration allows
either the first or the last twelve by either criterion. For
seventeen, the increasing enumeration counts the exceptional lists.
The deletion test identifies the lists avoiding the fives, and the
decreasing enumeration matches its outstanding lists bijectively to
the direct labelings. In this latter order 4\,440\,320\,906
seventeen-lists use a six, 97\,237\,457 use a five and a twelve,
and 9287 use the last table.
\end{proof}

\subsection{The eight retained positions}

\begin{lemma}\label{lem:eightpositions}
Suppose $d=17$, $x_5\le7$ and $21\le x_{15}\le N\le32$.
There is a supplied six, or $x_1,\ldots,x_{10},x_{15},x_{16}$
are hub-zero.
\end{lemma}
\begin{proof}
Retain $x_1,\ldots,x_5,x_{15},x_{16},N$. There are
$\binom{10}{5}\binom{14}{3}=91728$ possibilities. We first verify
a table of 4659 supplied sixes. Testing all choices of six of the
eight positions for membership in this table covers 88378 of the
possibilities. We check that the list retained for the next step
consists of exactly the 3350 others.

A second table of 1788 verified supplied sixes covers another 3346
possibilities.
Each remaining one has five equal lengths $a$ followed by three
equal lengths $b$. For each $y\in[a,b]$ adjoin $y$ and test whether
some six of the resulting lengths form an entry of the second
table. The values for which this still fails are as follows.
\[
\begin{array}{ccl}
\toprule
a&b&\text{remaining values of }y\\
\midrule
4&24&4,24\\
6&21&6,8,21\\
6&23&6,23\\
6&24&6,10,24\\
\bottomrule
\end{array}
\]
If there is still no supplied six, each of the nine intervening
positions must use a value in the indicated row. Thus there are
at most $2\binom{10}{9}+2\binom{11}{9}=130$ sorted completions.
Taking $x_1,\ldots,x_{10},x_{15},x_{16}$ gives 54 distinct lists.
For each we verify an explicit hub-zero labeling. A second check
counts all $8\,532\,944\,600$ completions of the 3350 possibilities,
using a supplied six as soon as one is found.
\end{proof}

\subsection{Completion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
By Theorem~\ref{thm:hub} and the beginning of this section it remains
to consider $d=17$.

If $N\ge59$, supply six including $N$ by Theorem~\ref{thm:supply}.
If $N\le20$, apply Lemma~\ref{lem:short17}(i). A supplied six
leaves eleven nonunit legs. The other two outcomes in the short
range give a hub-zero list or a supplied five with hub-zero
complement.

Suppose $21\le N\le58$. Whenever we put zero at the hub of a
twelve avoiding the last position, the other five include $N$
and are supplied by Proposition~\ref{prop:known}(iv). In particular,
if $x_{15}\le20$, apply Lemma~\ref{lem:short17}(ii) to the first
fifteen positions.

We may now assume $x_{15}\ge21$. If $x_4\le3$, use
Proposition~\ref{prop:strong}(ii) on the first four lengths together
with $x_{16},N$. If $x_4\ge4$ and $x_5\le2N-59$, then
$F(x_5)\le N-30$. Apply Proposition~\ref{prop:strong}(i) to the
first five together with $N$.

There remains $x_5\ge2N-58$. If $x_5\ge8$, the twelve
$x_5,\ldots,x_{16}$ satisfy $2x_{16}\le x_5+58$, so
Lemma~\ref{lem:twelve} applies. Otherwise $2N\le65$ and hence
$N\le32$. Lemma~\ref{lem:eightpositions} gives the required six
or twelve. This exhausts the cases, and Lemma~\ref{lem:glue}
restores any number of unit legs.
\end{proof}

\begin{example}
Take sixteen legs of length two, one of length 59 and $u$ unit
legs. Supply five twos and the long leg. The cut is $5+29=34$.
The remaining eleven twos have paths
$(2i,23-2i)$, $1\le i\le11$, from zero. The initial differences
are the even numbers through 22 and the other differences are
$|4i-23|$, the odd numbers through 21. Give the units the next $u$
labels. After gluing, the hub has label 34, the inside differences
are $1,\ldots,22+u$ and the six outside legs give
$23+u,\ldots,91+u$.
\end{example}
\clearpage
\section{Scope of the computation}\label{sec:computation}

Besides the results quoted in Proposition~\ref{prop:known}, the proof
depends on finite enumerations and on the verification of rules for
infinite families. We describe the distinction.

For an individual list it suffices to give the labels in order along
each leg, omitting the common zero. For example, in the proof of
Lemma~\ref{lem:short17} a row for $k$ legs gives the $k$ lengths
followed by one label for each nonhub vertex. Starting afresh at zero
for each leg, mark each new label and each absolute difference.
Both sets of marks must fill their prescribed intervals without
repetition. For a supplied list also check that each edge crosses
the cut. If a tip is to be continued, check its position as well.

For a placement by pieces we use Lemma~\ref{lem:pieces}. We must
check both the order of the pieces along each leg and the order in
which the intervals are allocated. For an infinite family we must
further prove the placement conditions throughout its domain, as in
Section~\ref{low:arithmetic}. In particular, even when the endpoint
inequalities hold on a progression, a single term may give the
excluded equality in \eqref{eq:legal}.

In the larger calculations we divide a region into subregions
until we can apply a rule or prove that no integer point remains.
The search for a suitable rule does not enter the proof. We check
the rule on the region where we use it and account for every part
left over. When the remaining points are treated individually, we
recover the list of these points and check the labeling of each.
Agreement of the numbers of points alone would not suffice.

The largest trees are generated again during verification. The
proof depends on the programs which check the labelings, the
subdivisions and the arithmetic arguments. The supplement includes Lean~4
proofs of the gluing and doubling lemmas and of the path
constructions in Section~\ref{sec:basic}. It also checks the deductions
of Theorems~\ref{thm:ordinary} and~\ref{thm:hub} from explicitly stated
hypotheses. These include the results of the large computations,
which have not been formalized in Lean.

\paragraph{Computational material.}
The programs, finite tables and rules are collected in the repository
\begin{center}
\url{https://github.com/mihai906/graceful-spiders-17}
\end{center}
The verification guide lists the computations in the order of
Sections~\ref{sec:six}--\ref{sec:ordinary} and gives instructions for
reproducing them. The SHA-256 digest of the index of the \(1\,487\)
input files begins with \texttt{224e0dddb2ad115e}.

\paragraph{Use of generative AI.}
We used OpenAI Codex to develop and test constructions, to write and
check the verification programs, to prepare the partial Lean formalization,
and to draft and revise the manuscript. We used Google Antigravity
for a separate review of the manuscript and to repeat selected
computational checks.

\medskip
\noindent\begin{minipage}{0.995\linewidth}\raggedright
\small
Bogdan Dumitru\\
Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
\emph{Email address:} \href{mailto:bogdan.dumitru@fmi.unibuc.ro}{\texttt{bogdan.dumitru@fmi.unibuc.ro}}

\smallskip
Mihai Nacu\\
Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
\emph{Email address:} \href{mailto:mihainacu906@gmail.com}{\texttt{mihainacu906@gmail.com}}
\end{minipage}\par
\end{document}